\documentclass[11pt]{article}
\usepackage[hmargin=.81in,vmargin=.77in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor,tikz}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=blue!45!black,urlcolor=blue!45!black,citecolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Facets of Single-Parity-Check Polytopes over Prime Fields},pdfauthor={Robert Hildebrand, Gretchen L. Matthews, Ivan Tarasenkov}}
\usepackage{fancyhdr}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\newcommand{\F}{\mathbb F}\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\supp}{supp}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}
\DeclareMathOperator{\cone}{cone}
\begin{document}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 3pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}

\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{HTML}{1A334A}
\definecolor{jade}{HTML}{006C74}
\definecolor{clay}{HTML}{B23E24}
\definecolor{vio}{HTML}{714A98}
\definecolor{grid}{HTML}{D8DFE3}
\newcommand{\HH}{\mathcal H}\newcommand{\TT}{\mathcal T}
\title{Facets of Single-Parity-Check Polytopes over Prime Fields}
\author{Robert Hildebrand\thanks{Grado Department of Industrial and Systems Engineering, Virginia Tech, Blacksburg, VA 24061 USA.}
\and Gretchen L. Matthews\thanks{Department of Mathematics, Virginia Tech, Blacksburg, VA 24061 USA.}
\and Ivan Tarasenkov\thanks{Department of Mathematics, Virginia Tech, Blacksburg, VA 24061 USA.}}

\date{31 December 2026}
\maketitle
\begin{abstract}
We study the facet structure of single-parity-check polytopes over prime fields and its implications for linear-programming decoding of nonbinary linear codes. For every odd prime $p$ and every full-support check of length $n\ge3$, we prove that each noncoordinate facet can be normalized so that at most
\(
\sum_{j=1}^{p-2}\left\lfloor\frac{p-2}{j}\right\rfloor
\)
positions have coefficient rows different from a common reference row. This bound is independent of $n$ and is $O(p\log p)$. The common row, defined as the pointwise maximum of the normalized position costs, is subadditive when $n\ge p$. Rosnes and Helmling gave the complete ternary description and proved that their proposed inequalities over the five- and seven-element fields define facets. We prove their two completeness conjectures for every length $n\ge3$. Over $\F_5$ we classify tight words and exclude tied minima. Over $\F_7$ we reduce completeness to 53 finite cone inclusions and verify them exactly. Lean formalizations cover the bound and all three descriptions.
\end{abstract}

\section{Introduction}
How much can the coefficients of a facet vary across the positions of a single parity check? A check may have arbitrarily many positions, yet after normalization all but a bounded number use the same coefficient row. The bound depends only on the field size. For fields of sizes three and five, all coefficient rows agree at every position. Over \(\mathbb{F}_7\), one or two positions can break this symmetry.

Single-parity-check (SPC) constraints are the local building blocks of linear codes. A parity-check matrix describes a code as the intersection of the SPC codes defined by its rows. Their convex hulls therefore determine the local polyhedral constraints used by linear-programming (LP) decoders. The geometry of a single check is especially important for sparse-graph codes, since an LP decoder imposes one local constraint for each parity check and the number and structure of the defining inequalities affect the size of the resulting optimization problem \cite{UsingLPToDecodeBLCs_FeldWainKarg,5208570}.

Binary codes remain central in coding theory, but nonbinary alphabets are useful when the channel or modulation naturally has a nonbinary input alphabet, and nonbinary low-density parity-check (LDPC) codes can exploit symbol-level structure unavailable to binary representations. Davey and MacKay introduced and analyzed LDPC codes over $\mathrm{GF}(q)$, $q>2$, establishing a standard framework for nonbinary sparse-graph coding \cite{DaveyMacKayGFq}. In linear network coding, intermediate nodes also use finite-field addition and multiplication to form linear combinations of incoming packets \cite{HoEtAlRLNC}.

The binary LP-decoding formulation of Feldman, Wainwright, and Karger relates codeword decoding to a linear program over local codeword polytopes \cite{UsingLPToDecodeBLCs_FeldWainKarg}. Their formulation established the local-polytope relaxation as a tractable alternative to maximum-likelihood decoding. Flanagan, Skachek, Byrne, and Greferath extended this approach to nonbinary linear codes by representing each symbol with indicator coordinates and deriving local parity-check inequalities \cite{5208570}. Their formulation supplies the nonbinary SPC polytopes whose facets are studied here.

For a binary check of length $n\ge3$, the parity polytope has $2^{n-1}$ forbidden-set facets, one for each odd subset of positions \cite{JeroslowParityPolytope,FeldmanThesis}. A separate analysis treats the extension field $\mathbb F_4$ \cite{HMTF4}. Table~\ref{tab:overview} covers odd prime fields.

Rosnes and Helmling developed adaptive LP decoding over prime fields \cite{RosnesHelmling_ALP_PrimeFields}. They gave the complete ternary description \cite[Theorem~3]{RosnesHelmling_ALP_PrimeFields}. Dinu and Vodi\v{c}ka \cite{DinuVodicka} also describe this polytope in the language of phylogenetic trees. For five and seven symbols, Rosnes and Helmling proved that their proposed inequalities define facets \cite[Propositions~6--9]{RosnesHelmling_ALP_PrimeFields}. They verified completeness numerically for lengths $3,4,5$ over $\F_5$ and $3,4$ over $\F_7$. We prove that these families exhaust the noncoordinate facets for every length $n\ge3$, establishing their Conjectures~2 and~3.

Let $p$ be an odd prime, $n\ge3$, $[n]=\{1,\ldots,n\}$ and $\F_p^*=\F_p\setminus\{0\}$. For a full-support check $h\in(\F_p^*)^n$ and syndrome $s\in\F_p$, put
\[
 C_s(h)=\left\{c\in\F_p^n:\sum_{i=1}^n h_i c_i=s\right\},\qquad C(h)=C_0(h).
\]
The class $C_0(h)$ is a linear code, whereas $C_s(h)$ for $s\ne0$ is an affine coset of that code. A one-hot vector for a symbol $a\in\mathbb F_p$ is the standard unit vector $e_a$ whose coordinate indexed by $a$ is $1$ and whose other coordinates are $0$. The full-indicator vector $\widehat{\mathsf F}(c)$ concatenates the vectors $e_{c_i}$ and has coordinates
\[
\widehat{\mathsf F}(c)_{a,i}=\mathbf 1_{\{c_i=a\}},\qquad a\in\mathbb F_p,\ i\in[n].
\]
Thus each position contributes a one-hot block, including the coordinate for the zero symbol. We write $\operatorname{conv}$ for the convex hull, the set of all finite convex combinations, and define the SPC polytope by
\[
P(h)=\operatorname{conv}\{\widehat{\mathsf F}(c):c\in C(h)\}.
\]
Since each $h_i\in\mathbb F_p^*$, the coordinatewise bijection $c_i\mapsto h_i c_i$ removes the check coefficients from the constraint. This gives an affine isomorphism between $P(h)$ and the polytope of the all-ones check
\[
P_n=\operatorname{conv}\left\{\widehat{\mathsf F}(c):c\in\mathbb F_p^n,\ \sum_{i=1}^n c_i=0\right\}.
\]
This standard reduction \cite[Section~IV-B]{RosnesHelmling_ALP_PrimeFields} transfers the all-ones classification to every full-support check by permuting the symbol coordinates at each position $i$ via $a\mapsto h_i a$. It preserves the one-hot condition and maps codewords of $C(h)$ bijectively to zero-sum words. This reduction concerns the local SPC polytope and does not identify distinct global codes or their decoding behavior.

\begin{definition}[Symbol costs and noncoordinate facets]\label{def:cost}
For each position $i\in[n]$, a \emph{symbol-cost function} is a map $a_i:\mathbb F_p\to\mathbb R$. Write $f_{g,i}$ for the indicator coordinate of symbol $g$ at position $i$. The row $a_i$ supplies the coefficients in $\sum_g a_i(g) f_{g,i}$. The cost of a word $c\in\mathbb F_p^n$ is $\sum_{i=1}^n a_i(c_i)$. A valid cost inequality for a specified syndrome class has the form $\sum_{i=1}^n a_i(c_i)\ge\delta$ for every word $c$ in that class. A word is \emph{tight} if equality holds and \emph{strict} if the inequality is strict. A \emph{noncoordinate facet} is a facet other than a coordinate facet $f_{a,i}\ge0$.
\end{definition}

\begin{definition}[Exceptional position]\label{def:exception}
After centering each row at a minimizing symbol and scaling as in \eqref{eq:normalize}, write $A_i$ for the resulting row. The \emph{reference row} is $B(g)=\max_i A_i(g)$. A position $i$ is \emph{exceptional} if $A_i(g)<B(g)$ for some $g$. The maximum is taken separately at each symbol, so $B$ need not occur as a row.
\end{definition}

Our general structural result, Theorem~\ref{thm:harmonic}, shows that every noncoordinate facet can be normalized to have at most
\[
D_{\mathrm{sum}}(m)=\sum_{j=1}^{m}\left\lfloor\frac{m}{j}\right\rfloor\le mH_m,\qquad
m=p-2,\quad H_m=\sum_{j=1}^{m}\frac1j,
\]
exceptional positions. Since $H_m\le1+\log m$, the bound is $O(p\log p)$ and does not depend on the check length. The reference row is subadditive when $n\ge p$.

Table~\ref{tab:overview} separates the general bound from the exact classifications. Each total facet count includes a further $pn$ coordinate facets and excludes the $n$ affine-hull equations.
\begin{table}[!ht]
\centering\small
\caption{Noncoordinate facets for full-support checks of length $n\ge3$. The ternary count follows from Rosnes and Helmling \cite[Theorem~3]{RosnesHelmling_ALP_PrimeFields}. The next two counts follow from their Conjectures~2 and~3, proved here.}
\label{tab:overview}
\begin{tabular}{@{}lll@{}}\toprule
Field & Exceptional positions & Number of noncoordinate facets\\\midrule
$\F_3$ & $0$ & $2\cdot3^{n-1}$\\
$\F_5$ & $0$ & $8\cdot5^{n-1}$\\
$\F_7$ & At most $2$ & $(24+6n+2n(n-1))7^{n-1}$\\
General odd prime $p$ & At most $D_{\mathrm{sum}}(p-2)=O(p\log p)$ & Open in general\\\bottomrule
\end{tabular}
\end{table}

In the computational parts, a certificate means finite exact data whose stated identities verify a claimed membership, inequality, or cone-generation assertion.

After the decoding model and general bound (Sections~\ref{sec:prelim}--\ref{sec:normalize}), we treat three and five symbols (Sections~\ref{sec:small}--\ref{sec:comparison}), then seven (Sections~\ref{sec:facets}--\ref{sec:exact}). Section~\ref{sec:verification} summarizes the verification.

\section{The LP decoding model}\label{sec:prelim}

Each word uses exactly one symbol per position. The resulting column sums $\sum_g f_{g,i}=1$ hold on the whole polytope. At a shared position, all checks use the same variables so that their symbol marginals agree.

In LP decoding, the channel observation supplies a real symbol cost $\lambda_i(g)$ for assigning symbol $g$ to position $i$. For a memoryless channel, one common choice is the negative log-likelihood, $\lambda_i(g)=-\log \Pr(y_i\mid g)$. The decoder minimizes the linear objective
\[
\sum_{i=1}^n\sum_{g\in\mathbb F_p}\lambda_i(g)f_{g,i}
\]
over the global LP relaxation obtained by imposing the SPC-polytope constraints for each parity check on these shared variables. The objective costs $\lambda_i(g)$ depend on the observation. The facet coefficients studied below depend only on the check.

The LP relaxes the maximum-likelihood decoding problem. Iterative decoders use the same checks to pass messages on a factor graph. For each possible symbol at a given position, sum-product (belief propagation) sums products of incoming likelihoods over compatible assignments to the other positions. Min-sum approximates the corresponding negative log-likelihood by minimizing the sum of incoming costs. Declercq and Fossorier study reduced-complexity message-passing algorithms for nonbinary LDPC codes and compare their decoding performance with sum-product decoding \cite{DeclercqFossorier}. Their results quantify the performance-complexity tradeoff introduced by approximating sum-product check updates with min-sum-type updates.

\section{Normalization of single-check inequalities}\label{sec:normalize}
\begin{center}
\small
\begin{tabular}{@{}lll@{}}\toprule
 & Center at row minima & Center at a tight word\\\midrule
Syndrome & $1$ & $0$\\
Right-hand side & $1$ & $0$\\
Cost of symbol $0$ & $0$ in each row & $0$ in each row\\
Other costs & Nonnegative & May be negative\\
Used for & General bound and $p=3,5$ & Seven-symbol completeness\\\bottomrule
\end{tabular}
\end{center}
Both normalizations preserve the face up to symbol permutations. Centering at minima lets us bound the support of a tight word. Centering at a tight word lets us add inequalities that are tight at zero.

Write $a_i$ for the original rows and $A_i$ for normalized rows. A word with exactly two or three nonzero symbols is called a two-position or three-position word, respectively.
We first identify the affine hull. An equation holding on every tight word of a facet is a linear combination of its supporting equation and the column-sum equations.

\begin{definition}[Coverage]
A set of tight words has \emph{coverage} if, for every position $i\in[n]$ and
every symbol $a\in\mathbb F_p$, at least one tight word $t$ satisfies $t_i=a$.
A valid inequality (equivalently, its coefficient array) has \emph{coverage}
if its set of tight words does.
\end{definition}

For the all-ones check, the following dimension and coordinate-facet results are due to Rosnes and Helmling \cite[Proposition~1]{RosnesHelmling_ALP_PrimeFields}. We give a proof that also explains the extension to every syndrome.

\begin{lemma}\label{lem:affine-coordinate}
For odd prime $p$ and $n\ge3$, the full-indicator polytope over $\F_p$ has dimension $(p-1)n$, and every $f_{a,i}\ge0$ defines a distinct facet. These conclusions also hold for every affine syndrome class and every full-support check.
\end{lemma}
\begin{proof}
Normalize an equation $\sum_{i=1}^n a_i(c_i)=\delta$ on all zero-sum words by subtracting $a_i(0)$ from each coefficient row. The zero word gives $\delta=0$. Two-position words give $a_i(u)+a_j(-u)=0$; a third position shows all $a_i$ coincide. Three-position words then give additivity. A real-valued additive function on $\F_p$ is zero. Hence only the column-sum equations remain.

For the face $f_{0,1}=0$, suppose $\sum_{i=1}^n a_i(c_i)=\delta$ on all zero-sum words with $c_1\ne0$. Choose distinct $j,k\in[n]\setminus\{1\}$, possible since $n\ge3$. For $s\ne0$ and $y\in\F_p$, set $c_1=-s$, $c_j=y$, $c_k=s-y$ and all remaining entries to zero. This word has sum zero and $c_1\ne0$. Therefore
\[
 a_j(y)+a_k(s-y)=K(s),\qquad K(s)=\delta-a_1(-s)-\sum_{i\notin\{1,j,k\}}a_i(0).
\]
Since $p$ is odd, we may subtract the identities for $s=1,2$. The difference $a_k(u+1)-a_k(u)$ is constant. Summing over $u\in\F_p$ makes it zero. Thus $a_k$ is constant. Interchanging $j,k$ proves the same for $a_j$, and varying the pair gives constancy of every $a_i$ with $i\ne1$. The function $a_1$ is constant on $\F_p^*$, with only $a_1(0)$ free. Consequently this face has no further equation beyond $f_{0,1}=0$ and the column sums, so it is a facet. Permuting positions and translating by zero-sum words gives every coordinate facet; their normals are distinct modulo the column sums. Symbol translations and the bijections $c_i\mapsto h_ic_i$ give the final assertion.
\end{proof}

Every noncoordinate facet has coverage: otherwise its entire face lies in a coordinate facet, forcing the two facets to coincide.

\paragraph{Centering at row minima.}
Because each $h_i\in\mathbb F_p^*$ can be absorbed into a relabeling $c_i\mapsto h_i c_i$ of the symbols at position $i$, we may assume that all check weights are 1 in the local analysis. For each position $i$, choose a symbol $\mu_i$ that minimizes the row $a_i$ of $\sum_{i=1}^n a_i(c_i)\ge\delta$. Set
\[
 b=-\sum_{i=1}^n\mu_i\in\F_p,\qquad d=\delta-\sum_{i=1}^n a_i(\mu_i)\in\R .
\]
If $d<0$ there is no tight word. If $d=0$ every tight word uses only minima, so coverage would make the bound an identity. For a noncoordinate facet $d>0$, and $b\ne0$ since otherwise $\mu$ itself violates the bound. Scale symbols in the field and costs in the reals. This gives
\begin{equation}\label{eq:normalize}
 c_i=\mu_i+b t_i,\qquad A_i(g)=\frac{a_i(\mu_i+bg)-a_i(\mu_i)}{d},
 \qquad \sum_{i=1}^n A_i(t_i)\ge1\quad(\textstyle\sum_{i=1}^n t_i=1).
\end{equation}
Here $A_i(0)=0$ and $A_i\ge0$. The word with a $1$ at position $i$ and zeros elsewhere forces $A_i(1)\ge1$, while coverage bounds every entry by one. Thus $A_i(1)=1$.

\paragraph{Recovery from tight words.}\label{par:recovery}
Suppose $D_i(0)=0$ for every $i$ and $\sum_i D_i(t_i)=0$ on every tight word of a normalized facet. By Lemma~\ref{lem:affine-coordinate} and facetness, this equation is a multiple of the supporting equation plus a linear combination of the column-sum equations. Comparing the coefficients at zero eliminates every column multiplier. Comparing right-hand sides then forces the remaining multiplier to vanish, since the normalized right-hand side is one. Hence $D=0$.

\paragraph{Centering at a tight word.}

For an all-ones check, choose a tight codeword $w$ and put $t_i=c_i-w_i$. Then $\sum_i t_i=0$. The rows $A_i(g)=a_i(w_i+g)-a_i(w_i)$ satisfy $\sum_i A_i(t_i)\ge0$ with equality at the zero word. A negative entry is possible because $w_i$ need not minimize $a_i$.

\subsection{Support bounds for tight words}
We now return to nonnegative costs and syndrome one. A selection of nonzero symbols, with at most one symbol chosen at each of several distinct positions, and with total cost less than 1 cannot contain a subcollection summing to one. Over a prime field this limits its size.

\begin{proposition}\label{prop:prime-tight}
Let $p$ be prime and let $n$ be a positive integer. Suppose $A_i(0)=0$, $A_i\ge0$ and $\sum_{i=1}^n A_i(t_i)\ge1$ whenever $\sum_{i=1}^n t_i=1$ in $\F_p$. Let $T=\{i:A_i(a)=0\text{ for some }a\ne0\}$ and $\supp(t)=\{i:t_i\ne0\}$. Then
\[
 |T|\le p-2,\qquad |T\cup\supp(t)|\le p-1\quad\text{for every tight word }t.
\]
\end{proposition}
\begin{proof}
The subset sums of any list of $p-1$ nonzero symbols, with repetitions permitted, include every element of $\F_p$. Starting with $S=\{0\}$, each new symbol $a$ replaces $S$ by $S\cup(S+a)$. This increases its size unless $S=\F_p$, since $a$ generates the additive group.

Consequently, any choice of nonzero symbols in distinct positions with total cost less than 1 uses at most $p-2$ positions. Otherwise a subset sums to one and setting all other entries to zero contradicts validity. Choosing a free nonzero symbol at each position in $T$ gives the first bound.

In a tight word $t$, no zero-sum block can contain a positive-cost entry, since deleting it preserves the syndrome. Choose a positive-cost position $i$, which exists since the total cost is one. On $(T\cup\supp(t))\setminus\{i\}$ keep the nonzero entries of $t$ and replace each zero by a free nonzero symbol. The cost is less than 1, so this set has size at most $p-2$.

Thus the joint bound gives $|\supp(t)|\le p-1$ even without strict positivity.
\end{proof}

Under coverage, if all rows equal $B$ and $n\ge p$, Proposition~\ref{prop:exchange} below implies that $B$ is subadditive. A nonzero symbol of cost zero would then generate the whole field at zero cost, contradicting $B(1)=1$.

\subsection{An exchange bound for each symbol}
Assume the normalization \eqref{eq:normalize} and coverage. We bound the number of exceptional positions by exchanging a symbol with a zero in a tight word.

\begin{definition}[Cheap positions]\label{def:cheap}
Let $A_1,\ldots,A_n$ be normalized rows and let $B$ be the reference row of
Definition~\ref{def:exception}, $B(a)=\max_{i\in[n]}A_i(a)$. For a symbol $a\in\mathbb F_p$, the
set of \emph{cheap positions} for $a$ is
\[
 E_a=\{\,j\in[n]: A_j(a)<B(a)\,\}.
\]
An occurrence $t_i=a$ in a word $t$ is \emph{expensive} if $A_i(a)=B(a)$.
\end{definition}

Expensive occurrences in tight words control the cheap positions. Let $t$ be a
tight word with an expensive occurrence $t_i=a$, and let $j\in E_a$ with
$t_j=0$. The word $t'$ obtained by setting $t'_i=0$ and $t'_j=a$ still satisfies
$\sum_k t'_k=1$, and
\[
 \sum_{k=1}^n A_k(t'_k)=1-B(a)+A_j(a)<1,
\]
contradicting validity. Hence
\begin{equation}\label{eq:exchange}
 E_a\subseteq\supp(t)\setminus\{i\}
 \quad\text{for every tight word $t$ with an expensive occurrence $t_i=a$.}
\end{equation}
Since $|\supp(t)|$ is bounded by Proposition~\ref{prop:prime-tight}, this
bounds each $E_a$, and hence the number of exceptional positions.

\begin{proposition}[Exceptional positions]\label{prop:exchange}
Assume $n\ge1$, the hypotheses of Proposition~\ref{prop:prime-tight}, and coverage. Put $B(a)=\max_i A_i(a)$ and $E_a=\{j:A_j(a)<B(a)\}$. Then
\[
 |E_a|\le p-2,\qquad
 |\{j:A_j\ne B\}|\le(p-2)^2.
\]
If $n\ge p$, the function $B$ is subadditive, even when no single position has the entire reference row $B$.
\end{proposition}
\begin{proof}
We have $A_i(1)=1$ by validity on the word with a single $1$ and coverage, so $E_0=E_1=\varnothing$. For $a\ne0$, choose $i$ attaining $B(a)$ and a tight word $t$ with $t_i=a$. By \eqref{eq:exchange}, $|E_a|\le|\supp(t)|-1\le p-2$, where the last inequality follows from Proposition~\ref{prop:prime-tight}. Taking the union over $a\notin\{0,1\}$ proves the second bound.

For $a=x+y\ne0$ choose $i,t$ as before. When $n\ge p$ there is a position $j$ with $t_j=0$. Replace $(a,0)$ by $(x,y)$ at $i,j$. Validity gives
\[
 B(x+y)=A_i(a)\le A_i(x)+A_j(y)\le B(x)+B(y).
\]
For $x+y=0$ use nonnegativity.
\end{proof}

\subsection{A joint count of exceptional positions}
Counting the cheap positions separately gives a quadratic bound. To improve it, we cover these positions by supports of minimum-cost words, one for each relevant symbol. Only positions private to a word disappear when we remove it. We will show that private positions across all words compete for the same $p-2$ possible nonzero subset sums other than one. This gives a small loss at each removal.

\begin{definition}[Witness and private position]
For a symbol $a$ with $B(a)>0$, a \emph{witness} is a minimum-cost word of syndrome $1-a$ used to certify an exceptional position for $a$. Given a family $\{w^a:a\in J\}$ of witness words, a position $i$ is \emph{private to $w^a$ in $J$} if $w^a_i\ne0$ and $w^b_i=0$ for every $b\in J\setminus\{a\}$.
\end{definition}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.62cm,y=.52cm,font=\small]
\foreach \i in {1,...,6}{\node[ink] at (\i,3) {\i};}
\foreach \j/\l in {2/a,1/b,0/c}{\node[left] at (.5,\j) {$S_{\l}$};
\foreach \i in {1,...,6}{\draw[grid] (\i,\j) circle (3pt);}}
\foreach \x/\y in {1/2,4/1,6/0}{\fill[clay] (\x,\y) circle (3pt);}
\foreach \x/\y in {2/2,3/2,2/1,5/1,3/0,5/0}{\fill[jade] (\x,\y) circle (3pt);}
\draw[->,ink,thick] (7,1.1)--node[above]{remove $S_b$}(11,1.1);
\begin{scope}[xshift=7.44cm]
\foreach \i in {1,...,6}{\node[ink] at (\i,3) {\i};}
\foreach \j/\l in {2/a,0/c}{\node[left] at (.5,\j) {$S_{\l}$};
\foreach \i in {1,...,6}{\draw[grid] (\i,\j) circle (3pt);}}
\foreach \x/\y in {1/2,2/2,5/0,6/0}{\fill[clay] (\x,\y) circle (3pt);}
\foreach \y in {0,2}{\fill[jade] (3,\y) circle (3pt);}
\end{scope}
\end{tikzpicture}
\caption{An illustration of the support count. Filled dots mark occupied positions. Rust dots are private, teal dots shared. Removing $S_b$ loses only position 4 from the union. Positions 2 and 5 become private, so we count again before the next removal.}
\label{fig:private}
\end{figure}
\begin{theorem}[Harmonic bound]\label{thm:harmonic}
Let $p$ be prime. Under the hypotheses of Proposition~\ref{prop:exchange}, let $E=\{i:A_i\ne B\}$ and $m=p-2$. Then
\[
             |E|\le D_{\mathrm{sum}}(m)\le m H_m .
\]
In particular this applies to the normalized costs of every noncoordinate facet of a full-support check over an odd prime field. Empty sums are zero.
\end{theorem}

\begin{proof}
Put $G=\F_p\setminus\{0,1\}$. Only symbols in $G$ can contribute to $E$. Fix an order on positions and use residue order on symbols. For $a\in G$ with $B(a)>0$, choose a minimum-cost word $w^a$ of syndrome $1-a$. Break ties by taking the lexicographically first minimizer. When $B(a)=0$, the set $E_a$ is empty. In this case, take $w^a$ to be the zero word, the lexicographically first minimum-cost word of syndrome zero. Put $S_a=\supp(w^a)$.

We now show that the selected minimum-cost words cover the exceptional positions.
First suppose $B(a)>0$. Choose a position attaining $B(a)$ and a tight word using $a$ there. Coverage guarantees this choice. Setting that entry to zero gives a word of syndrome $1-a$. By minimality,
\[
              \sum_{i=1}^n A_i(w^a_i)\le 1-B(a).
\]
If $i\in E_a$ and $w^a_i=0$, inserting $a$ gives syndrome one at cost strictly less than 1. Thus $E_a\subseteq S_a$. If $B(a)=0$, the same containment holds because $E_a$ is empty. In both cases the chosen word costs less than one. No subset of its entries sums to one, since setting the other entries to zero cannot increase cost.

The exchange argument also yields disjoint nonzero subset sums for private positions.
For a nonempty set $J\subseteq G$ of witness indices, let the private positions of $w^a$ be those positions in its support that belong to no other witness in the subfamily indexed by $J$. Put
\[
 P_a=S_a\setminus\bigcup_{h\in J\setminus\{a\}}S_h,\qquad
 R_a=\left\{\sum_{i\in U}w^a_i:U\subseteq P_a\right\}\setminus\{0\}
 \quad(a\in J).
\]
The subset-sum growth argument of Proposition~\ref{prop:prime-tight} gives $|R_a|\ge |P_a|$. Indeed, the subset sums omit one, so their set is a proper subset of the field.

Suppose $a\ne h$ and a nonzero residue occurs in both $R_a$ and $R_h$, on subsets $U\subseteq P_a$ and $V\subseteq P_h$. Interchange the two words on $U\cup V$. Each word is zero on the other subset, so its syndrome is unchanged. The sum of the two costs is unchanged as well. By minimality neither cost can decrease, so both stay fixed. At the first exchanged position where the words differ, one of them becomes lexicographically smaller. Such a position exists because the shared sum is nonzero. This contradicts the tie rule. Consequently
\[
       \sum_{a\in J}|P_a|\le \sum_{a\in J}|R_a|
          =\left|\bigcup_{a\in J}R_a\right|\le p-2 .
\]

We now count the positions lost at each removal, as in Figure~\ref{fig:private}.
When $|J|=j$, some $a\in J$ has at most $\lfloor m/j\rfloor$ private positions. Removing $a$ shrinks the union of supports by exactly $|P_a|$. Recompute the private positions and repeat until no words remain. Since $E\subseteq\bigcup_{a\in G} S_a$, summing these losses gives the first bound. Dropping the floors gives the second.
\end{proof}

For $p=7$ the exchange estimate gives $25$, the harmonic estimate gives $5H_5=137/12$, and the integer bound gives $5+2+1+1+1=10$. The classification gives more information still. The finite reduction in Section~\ref{sec:profile} has a different purpose and must also handle signed arrays without coverage.

\section{The ternary example and quinary completeness}\label{sec:small}
We use $U$ for a template, a fixed row that can be placed at every position. When all rows equal $U$, their pointwise maximum $B$ is also $U$.
\subsection{The known ternary description}
We restate the theorem of Rosnes and Helmling \cite[Theorem~3]{RosnesHelmling_ALP_PrimeFields} to illustrate recovery from tight words. Their count includes $n$ column equations. In the group-based model on a claw tree, the leaf labels also sum to zero in $\mathbb Z/3\mathbb Z$. Eliminating the zero-symbol indicators gives the coordinates used by Dinu and Vodi\v{c}ka \cite[Theorem~2.2 in the preprint]{DinuVodicka}.
\begin{proposition}[Rosnes and Helmling]\label{prop:ternary}
Let $n\ge3$, $h\in(\F_3^*)^n$ and $U=(0,1,1/2)$ in residue order. The polytope $P(h)$ has $3n+2\cdot3^{n-1}$ facets. Besides the coordinate facets, they are
\[
 \sum_{i=1}^n\sum_{g\in\F_3} U\!\left(\frac{h_i(g-\mu_i)}{b}\right) f_{g,i}\ge1,
 \qquad \mu\in\F_3^n,\qquad b=-\sum_{i=1}^n h_i\mu_i\ne0 .
\]
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:ternary}]
Write the normalized rows as $(0,1,z_i)$. A pair of twos has syndrome one, so $z_i+z_j\ge1$ for $i\ne j$. Three twos cost at least $3/2$ by adding their pair bounds. A word with exactly one occurrence of the symbol $2$ needs at least two occurrences of $1$ to have syndrome one. Thus only singletons and pairs of twos can be tight, and the constant choice $z_i=1/2$ is valid. Subtract its equation from the proposed facet equation. The difference vanishes on every tight word and has zero right-hand side and zero costs at zero and one. The recovery test forces $z_i=1/2$ everywhere.

Conversely, take any affine equation on the tight words of the constant row. Subtract the zero-symbol coefficients using the column sums. Subtract a multiple of the supporting equality to make the right-hand side zero. Singleton words now force the coefficients at symbol one to vanish. The remaining differences satisfy $u_i+u_j=0$ for each pair. A triangle gives $u_i=0$ and every other position is linked to it. There are strict words, for instance $(1,1,2)$ padded by zeros. This proves facetness. The unique minimum recovers $\mu$ at each position. Its weighted sum has two nonzero choices, each allowing $3^{n-1}$ words. Lemma~\ref{lem:affine-coordinate} supplies the coordinate count.
\end{proof}

\subsection{Completeness of the two quinary families}
Rosnes and Helmling \cite[Proposition~6 and Conjecture~2]{RosnesHelmling_ALP_PrimeFields} proved facetness and conjectured completeness. We express their two families in normalized coordinates. Section~\ref{sec:comparison} verifies the parameter correspondence.

In increasing residue order the two templates are

\begin{equation}\label{eq:templates}
 U^{\mathrm I}=\left(0,1,\frac13,\frac12,\frac23\right),\qquad
 U^{\mathrm {II}}=\left(0,1,\frac34,\frac12,\frac14\right).
\end{equation}
\begin{theorem}[Conjecture 2 of Rosnes and Helmling]\label{thm:formulation}
Let $n\ge3$ and $h\in(\F_5^*)^n$. The polytope
$P(h)=\conv\{\widehat{\mathsf F}(c):c\in C(h)\}$ has dimension $4n$.
Its affine hull consists of the $n$ equations
\begin{equation}\label{eq:affine-hull}
 \sum_{g\in\F_5}f_{g,i}=1\qquad(i\in[n]).
\end{equation}
Relative to this affine hull, a complete and irredundant facet description consists of the $5n$ inequalities $f_{g,i}\ge0$ and
\begin{equation}\label{eq:compact-facets}
 \boxed{\quad\sum_{i=1}^n\sum_{g\in\F_5}
 U\!\left(\frac{h_i(g-\mu_i)}{b}\right)f_{g,i}\ge1,
 \qquad b=-\sum_{i=1}^n h_i\mu_i\ne0.\quad}
\end{equation}
Here $U\in\{U^{\mathrm I},U^{\mathrm {II}}\}$ is given in \eqref{eq:templates}, and $\mu$ ranges over all words in $\F_5^n$ with $\sum_{i=1}^n h_i\mu_i\ne0$. Each choice of $(U,\mu)$ defines a distinct noncoordinate facet. Thus $P(h)$ has exactly
\[
 5n+8\cdot5^{n-1}\quad\text{facets}.
\]
For each noncoordinate facet and every pair of positions $i\ne j$, all five codewords obtained by fixing $c_k=\mu_k$ for $k\notin\{i,j\}$ are tight.
For $h=\mathbf1$, this system is exactly the formulation in Rosnes and Helmling's Conjecture~2 \cite{RosnesHelmling_ALP_PrimeFields}, with degree $d=n$ and $8\cdot5^{n-1}+6n$ equations and inequalities.
\end{theorem}

For the remainder of this section, we work over $\F_5$. Write the normalized inequality as

\begin{equation}\label{f5:eq:normal}
 \sum_{i=1}^n A_i(t_i)\ge1\quad\left(\sum_{i=1}^n t_i=1\right),
 \qquad A_i=(0,1,x_i,y_i,z_i),\quad x_i,y_i,z_i\ge0.
\end{equation}
The \emph{cost} of a word $t$ is $\sum_{i=1}^n A_i(t_i)$. Here singleton words with symbol $1$ give $A_i(1)\ge1$, while coverage and nonnegative costs give $A_i(1)\le1$. Coverage likewise gives $x_i,y_i,z_i\le1$.

Validity of \eqref{f5:eq:normal} is equivalent to membership in the polyhedron $Q_n$ defined by nonnegativity and
\begin{align}
 x_i+z_j&\ge1,& y_i+y_j&\ge1,\label{f5:eq:pairs}\\
 x_i+x_j+x_k&\ge1,& y_i+z_j+z_k&\ge1,\label{f5:eq:triples}\\
 z_i+z_j+z_k+z_\ell&\ge1.&&\label{f5:eq:four}
\end{align}
Indices within each inequality are distinct. When $n=3$, there is only one $x$-triple inequality and no four-position inequality; the sufficiency argument is unchanged because the pattern $(4,4,4,4)$ cannot occur. To see sufficiency, remove zero-sum subsequences from any word of sum $1$. Discard zero symbols first. The resulting zero-sum-free sequence has length at most four, by the partial-sum pigeonhole argument, and is one of
\[
 (1),\ (2,4),\ (3,3),\ (2,2,2),\ (3,4,4),\ (4,4,4,4).
\]
To check the list, a sequence containing $1$ has no other entries, since those would sum to zero. A sequence without $1$ cannot contain both $2$ and $3$. Listing multiplicities of the remaining supports $\{2,4\}$ and $\{3,4\}$ up to length four gives exactly the displayed patterns. Their costs are at least one by the displayed inequalities, and deletion did not increase cost.

A normalized facet gives a vertex of $Q_n$. Indeed, in a strict convex combination of two valid normalized arrays, every tight word must be tight for both arrays. Their equations then agree up to scaling and row constants by Lemma~\ref{lem:affine-coordinate} and facetness. The fixed right-hand side and zero-symbol entries remove both freedoms.

In particular, the recovery argument in Section~\ref{sec:normalize} rules out facetness whenever a nonzero perturbation $D_i=(0,0,\xi_i,\eta_i,\zeta_i)$ has total cost zero on every tight word.

\subsection{Facetness of the two quinary templates}
We rederive facetness in the coordinates needed for the converse. A pair equation is the equality imposed by a tight word whose nonzero symbols occupy exactly two positions. These equations leave one free parameter. A tight triple supplies the missing equation, as Figure~\ref{fig:f5-fiber-coefficients} shows.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  vertex/.style={circle,draw=blue!45!black,fill=white,inner sep=2pt,minimum size=6mm},
  edge/.style={draw=blue!55!black,line width=.7pt}]
\node[font=\small\bfseries] at (2.6,0) {(a) Five tight words in one fiber};
\node[font=\small\bfseries] at (11,0) {(b) Tight pairs leave one free parameter};
\node at (1.1,-.65) {Position $i$};
\node at (4.1,-.65) {Position $j$};
\foreach \g/\h/\r in {0/1/0,1/0/1,2/4/2,3/3/3,4/2/4}{
  \node[vertex] (L\r) at (1.1,{-1.2-.65*\r}) {$\g$};
  \node[vertex] (R\r) at (4.1,{-1.2-.65*\r}) {$\h$};
  \draw[edge] (L\r)--(R\r);
}
\node[align=center] at (2.6,-4.8) {$t_i=g,\quad t_j=1-g$\\[3pt]
  $U(g)+U(1-g)=1$};
\node[font=\footnotesize] at (2.6,-5.65) {All other normalized symbols are zero.};
\draw[gray!35] (6.05,-.5)--(6.05,-5.95);
% Triangle of symbol-3 perturbation coordinates.
\node[vertex] (Y1) at (7.8,-1.15) {$\eta_1$};
\node[vertex] (Y2) at (6.9,-2.7) {$\eta_2$};
\node[vertex] (Y3) at (8.7,-2.7) {$\eta_3$};
\draw[edge] (Y1)--(Y2)--(Y3)--(Y1);
\node[font=\footnotesize] at (7.8,-3.35) {$\eta_i+\eta_j=0$};
\node at (7.8,-3.95) {$\eta_i=0$};
% K_{3,3} minus its diagonal, drawn as a six-cycle.
\node[vertex,fill=blue!8] (X1) at (12.05,-.9) {$\xi_1$};
\node[vertex] (Z2) at (13.35,-1.55) {$\zeta_2$};
\node[vertex,fill=blue!8] (X3) at (13.35,-2.65) {$\xi_3$};
\node[vertex] (Z1) at (12.05,-3.25) {$\zeta_1$};
\node[vertex,fill=blue!8] (X2) at (10.75,-2.65) {$\xi_2$};
\node[vertex] (Z3) at (10.75,-1.55) {$\zeta_3$};
\draw[edge] (X1)--(Z2)--(X3)--(Z1)--(X2)--(Z3)--(X1);
\node[font=\footnotesize] at (12.05,-3.85) {$\xi_i+\zeta_j=0\quad(i\ne j)$};
\node at (12.05,-4.4) {$\xi_i=t,\quad\zeta_i=-t$};
\node[draw=blue!35,rounded corners=2pt,fill=blue!3,align=center,
  inner sep=6pt] at (10.5,-5.55)
  {One tight triple finishes the argument:\\[2pt]
   $U^{\mathrm I}:\ 3t=0\qquad U^{\mathrm {II}}:\ {-2t}=0$};
\end{tikzpicture}
\caption{Two-position fibers and coefficient determination for the two templates.
(a) Fix $c_k=\mu_k$ outside positions $i,j$ and normalize as in
\eqref{eq:compact-facets}. The five edges give the five possible pairs
$(t_i,t_j)$ with sum $1$ in $\F_5$. Each has cost one for either template,
so all five codewords belong to the facet.
(b) After quotienting out the column-sum equations and fixing the scale of the inequality, singleton tight words force the perturbation coefficients at symbol $1$ to vanish. For three positions, the tight
symbol-$3$ pairs form a triangle, which forces $\eta=0$, while the tight
symbol-$2$/$4$ pairs form a connected six-cycle, leaving only
$\xi_i=t$, $\zeta_i=-t$. A tight triple forces $t=0$.
For $n>3$, the remaining positions are linked by the same pair equations.}
\label{fig:f5-fiber-coefficients}
\end{figure}

\begin{proof}[Sufficiency in Theorem~\ref{thm:formulation}]

Both templates satisfy \eqref{f5:eq:pairs}--\eqref{f5:eq:four}, so they are valid on the syndrome-$1$ code. To prove facetness, take any equation on their tight words. Subtract its zero-symbol coefficients and a multiple of the template inequality so that its right-hand side and zero-symbol coefficients vanish. Singleton tight words then force the symbol-$1$ coefficients to vanish. The pair equations give, for some $t\in\R$,
\[
 \xi_i=t,\qquad\zeta_i=-t,\qquad\eta_i=0\quad\text{for every }i;
\]
here $n\ge3$ makes the off-diagonal $x$--$z$ graph connected and the $y$-pair graph contain a triangle. For $n=2$, the sole $y$-pair equation would allow $\eta_1=-\eta_2\ne0$, so this coefficient argument would fail. For $U^{\mathrm I}$ a tight $x$-triple gives $3t=0$; for $U^{\mathrm {II}}$ a tight mixed triple gives $-2t=0$. Thus no additional equation exists, and each template defines a facet.

A strict example for either row is $(1,1,4)$ padded by zeros. For weighted checks the change

\[
 t_i=\frac{h_i(c_i-\mu_i)}b
\]

is a bijection onto the syndrome-one words. Hence this proof applies to every listed inequality. Moreover $U(g)+U(1-g)=1$ for both rows. When all but two symbols are fixed at their minima, all five possible completions are tight. Thus every symbol occurs at every position on the face, so it cannot be a coordinate facet.
\end{proof}

\subsection{How a tight triple determines the template}
For necessity, first allow ties at symbols two and four. Positivity at three alone will suffice to determine the row.

\begin{lemma}\label{f5:thm:positive}
If a normalized noncoordinate facet has $y_i>0$ for every $i$, then its coefficient rows all equal $U^{\mathrm I}$ or all equal $U^{\mathrm {II}}$.
\end{lemma}
\begin{proof}
Take a tight word and discard all occurrences of the field symbol $0$. We claim that no nonempty block of the remaining symbols sums to zero. If such a block existed, deleting it leaves a word of sum $1$, so validity forces the deleted block to have cost zero. It therefore uses only symbols $2$ and $4$, since symbol $1$ costs $1$ and symbol $3$ costs $y_i>0$. If both occur, it contains a zero-cost $(2,4)$ word of sum $1$; otherwise it consists only of $2$'s or only of $4$'s. Such a nonempty zero-sum block has at least five entries, and therefore contains $(2,2,2)$ or $(4,4,4,4)$ of zero cost and sum $1$. Each contradicts validity. Therefore every tight word is one of the six short patterns, up to inserted zero symbols and permutation.

If some $x_a+x_b+x_c=1$ is tight, then for each $\ell$ two positions $r,s$ in this triple differ from $\ell$. Since $x_r+x_s\le1$, the pair constraints give
\[
 z_\ell\ge1-\min(x_r,x_s)\ge\frac12.
\]
Thus every mixed triple $y_i+z_j+z_k$ is strictly greater than $1$, and every four-term $z$ sum is at least $2$. Apart from singleton equations, all tight word equations are pair equations or $x$-triple equations, and $U^{\mathrm I}$ satisfies every one of them. Hence $D=A-U^{\mathrm I}$ vanishes on all tight words, and facetness forces $D=0$.

If no $x$-triple is tight, the only possible tight word equations apart from singletons are pair equations, mixed triples, and four-term $z$ sums. The vector $U^{\mathrm {II}}$ satisfies every equation of these types. The same argument with $D=A-U^{\mathrm {II}}$ completes the proof.
\end{proof}

\subsection{Why each row has a unique minimum}
Lemma~\ref{f5:thm:positive} applies if symbol $3$ costs strictly more than zero in every row. We will exploit the freedom to change the minimizing symbols to show that a facet with a tied minimum cannot exist.

\begin{theorem}\label{f5:thm:main}

Over $\F_5$, every noncoordinate facet has a unique minimizing symbol in each coefficient row.

\end{theorem}
\begin{proof}
\emph{Step 1. Renormalization preserves ties.}
Suppose a normalized facet has a tied minimum. Choose $\mu\in\F_5^n$ with $A_i(\mu_i)=0$ at every position. Put $b=1-\sum_i\mu_i$. If $b=0$, this word has syndrome one and cost zero, contrary to validity. Thus $b\ne0$, and the rows
\[
 A'_i(t)=A_i(\mu_i+bt)
\]
define another normalized facet. Indeed, the symbol bijections preserve the syndrome-$1$ code, and coverage again gives $A'_i(1)=1$. The existence of a tied minimum is unchanged. Both templates have a unique minimizing symbol, so Lemma~\ref{f5:thm:positive} implies that every such normalization must have some $y_r=0$. There is at most one, since $y_i+y_j\ge1$.

\emph{Step 2. Reduce to two configurations.}
Let $\varepsilon_r\in\F_5^n$ have a single $1$ at position $r$. We seek either a row with $x_r=y_r=z_r=0$ or two distinct positions with $y_r=z_q=0$.
All quantities in the following reduction refer to the original array $A$. If some $z_q=0$ with $q\ne r$, we already have the two-position case $y_r=z_q=0$. Otherwise use $\mu=3\varepsilon_r$, which is a minimizing word because $y_r=0$. Here $b=1-3=3$ in $\F_5$, and
\[
 A'_r(3)=A_r(2)=x_r,\qquad A'_j(3)=A_j(4)=z_j>0\quad(j\ne r).
\]
Since the transformed facet must still have a zero symbol-$3$ coefficient, $x_r=0$. If also $z_r=0$, we have the one-position case. Otherwise, start again from $A$ and use $\mu=2\varepsilon_r$, which is legal because $x_r=0$. Now $b=1-2=4$, so
\[
 A'_r(3)=z_r>0,\qquad A'_j(3)=x_j\ (j\ne r),
 \qquad A'_r(4)=y_r=0.
\]
Some $A'_q(3)=0$ with $q\ne r$ is forced, giving the two-position case in this normalization. This exhausts the possibilities without assuming any of the other minima are unique.

\emph{Step 3. Construct a nonzero perturbation in both cases.}
In the transformed two-position case, relabel the positions so that $y_r=z_q=0$ and drop the primes. In both cases every nonzero symbol outside two positions $r,q$ costs one.
In the one-position case choose any $q\ne r$. Since $x_r=y_r=z_r=0$, the pair inequalities and coverage force $x_j=y_j=z_j=1$ for all $j\ne r$.
In the two-position case $y_r=z_q=0$, the pairs force $y_j=1$ for $j\ne r$ and $x_j=1$ for $j\ne q$. For $k\notin\{r,q\}$ the mixed triple $y_r+z_q+z_k\ge1$ forces $z_k=1$.

Write $a=t_r$, $v=t_q$. A tight word has at most one nonzero entry outside $r,q$. If there is none, then $a+v=1$. To cancel these words automatically, choose functions $P,R$ vanishing at $0,1$ and set
\[
 D_r(g)=P(g),\qquad D_q(g)=-P(1-g),\qquad D_k(g)=R(g)\quad(k\ne r,q).
\]
If there is one outside entry, it equals $1-a-v$, and $a,v$ must both cost zero. Hence it suffices to check
\[
 P(a)-P(1-v)+R(1-a-v)=0
 \qquad(a\in Z_r,\ v\in Z_q),
\]
where $Z_r,Z_q$ are supersets of the respective sets of zero-cost symbols at the two positions. The following choices list function values at $2,3,4$, in that order.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Case & $Z_r$ & $Z_q$ & $P$ & $R$\\
\midrule
One position & $\{0,2,3,4\}$ & $\{0\}$ & $(1,0,0)$ & $(0,0,-1)$\\
Two positions, $z_r=0$ & $\{0,3,4\}$ & $\{0,4\}$ & $(1,-2,-1)$ & $(1,2,3)$\\
Two positions, $z_r>0$ & $\{0,3\}$ & $\{0,2,4\}$ & $(2,1,1)$ & $(2,-1,1)$\\
\bottomrule
\end{tabular}
\end{center}
In the second row $x_q+z_r\ge1$ excludes $2$ at $q$. The other inclusions follow from the forced costs above. Direct substitution verifies the identity for the four, six and six pairs in the respective rows. For example, in the last row $(a,v)=(3,4)$ gives $P(3)-P(2)+R(4)=1-2+1=0$. In every row $D_r(2)\ne0$, contradicting facetness.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:formulation}, except for the comparison below]
By Theorem~\ref{f5:thm:main}, the cost of symbol $3$ is positive in every normalized row. Lemma~\ref{f5:thm:positive} therefore leaves exactly the two rows already proved sufficient. The minimizing word recovers $\mu$ from the facet, and then $b$ is fixed. Scaling to cost one at symbol one distinguishes the two rows by their values at two. There are $4\cdot5^{n-1}$ possible minimizing words. Doubling this number and adding the $5n$ coordinate facets proves the count. The dimension and affine hull follow from Lemma~\ref{lem:affine-coordinate}.
\end{proof}

\section{Matching the quinary building blocks}\label{sec:comparison}
We compare the two formulations in two steps. First we eliminate the zero-symbol indicator in each column. Then we match the shifts and scalar relabelings in Conjecture~2 to the parameters in Theorem~\ref{thm:formulation}.

\paragraph{Reduced coordinates.}
In the reduced coordinates of Flanagan et al.~\cite{5208570}, put

\[
 a_{g,i}=U\!\left(\frac{h_i(g-\mu_i)}b\right).
\]

Keep $f_{g,i}\ge0$ for $g\ne0$ and $\sum_{g\ne0}f_{g,i}\le1$. Substituting for $f_{0,i}$ turns \eqref{eq:compact-facets} into

\begin{equation}\label{eq:flanagan-facets}
 \sum_{i=1}^n\sum_{g\ne0}(a_{g,i}-a_{0,i})f_{g,i}
 \ge1-\sum_{i=1}^n a_{0,i}.
\end{equation}
Multiply both sides of \eqref{eq:flanagan-facets} by $6$ for $U^{\mathrm I}$ or $4$ for $U^{\mathrm {II}}$. The corresponding integer templates in \eqref{eq:compact-facets} are $(0,6,2,3,4)$ and $(0,4,3,2,1)$.

\paragraph{Shifts and relabelings.}
Conjecture~2 of \cite{RosnesHelmling_ALP_PrimeFields} uses
$\Phi(\Theta^{\mathbf m})\cup\Phi(\Theta^{\mathbf m'})\cup\Delta_5^n$, where \cite[Section V-E]{RosnesHelmling_ALP_PrimeFields} defines $\Phi(\Theta)=\bigcup_{\lambda\in\F_5^*}\varphi_\lambda(\Theta)$. Here $\varphi_\lambda$ applies the same scalar symbol permutation at every position. Thus the conjecture explicitly includes all four scalar relabelings, in addition to the building-block shifts $k_i$. Multiplication by $\lambda\ne0$ preserves the all-ones code because $\sum_{i=1}^n\lambda c_i=\lambda\sum_{i=1}^n c_i$.
Table~VII of \cite{RosnesHelmling_ALP_PrimeFields} gives the base rows $T=(0,1,2,3,4)$ and $(0,6,2,3,4)$, with $(\sigma,M)=(4,4)$ and $(1,6)$, respectively, where $M=T(\sigma)$. Their Definition~8 gives $t_k(g)=T(g+k)-T(k)$. Their Lemma~8, equations~(19a)--(19b), characterizes the unrotated inequalities by
\[
 \sum_{i=1}^n k_i=(n-1)\sigma\quad\text{in }\F_5,\qquad
 \kappa=(n-1)M-\sum_iT(k_i).
\]
Substituting the building blocks into $\sum_{i=1}^n t_{k_i}(c_i)\le\kappa$ and cancelling $\sum_iT(k_i)$ gives
\[
 \sum_{i=1}^n T(c_i+k_i)\le(n-1)M.
\] Directly,
$T(\sigma-u)=M-T(u)$. Set $\mu_i=\sigma-k_i$, so $\sum_{i=1}^n\mu_i=\sigma$. The inequality becomes
\[
 \sum_{i=1}^n T(\mu_i-c_i)\ge M.
\]
With $b=-\sigma$, this is \eqref{eq:compact-facets} for $h=\mathbf1$ and $U(u)=T(\sigma u)/M$. These are $U^{\mathrm {II}}$ and $U^{\mathrm I}$, respectively.

\paragraph{Recovering the shifts.}
Conversely, for any parameter $\mu$ with $b=-\sum_{i=1}^n\mu_i\ne0$, choose $\lambda=-\sigma/b$ and $k_i=\sigma-\lambda\mu_i$. Then $\sum_{i=1}^n k_i=(n-1)\sigma$, and applying the scalar relabeling $c_i\mapsto\lambda c_i$ to the building-block inequality gives precisely \eqref{eq:compact-facets}. This proves both inclusions. The $5n$ inequalities and $n$ independent column equations in $\Delta_5^n$ complete the identification, proving Conjecture~2 and the remaining assertion of Theorem~\ref{thm:formulation}. The conjecture's count includes those $n$ equations; the number of facets is smaller by $n$. Our formula gives $215$ facets at $n=3$ and $1020$ at $n=4$.

\section{Completeness of the six septenary families}\label{sec:facets}
The forward direction starts with a listed inequality and lifts it from three positions. For the converse we start with an arbitrary noncoordinate facet. Its centered coefficients can have either sign. Thus the bound of ten exceptional positions for nonnegative costs does not directly apply. Figure~\ref{fig:roadmap} shows where the finite computation enters.
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,text=ink,
stage/.style={draw=jade,rounded corners=2pt,fill=jade!4,align=center,minimum width=6.55cm,minimum height=.86cm},
go/.style={-Latex,thick,draw=ink!70}]
\node[stage] (a) at (0,0) {Translate a tight word to zero\\and center the facet coefficients};
\node[stage] (b) at (0,-1.34) {Retain 36 positions and a background row\\for long checks (Section~\ref{sec:profile})};
\node[stage] (c) at (0,-2.68) {Reduce generation to a local inclusion\\at each candidate (Section~\ref{sec:descent})};
\node[stage] (d) at (7.25,-2.68) {Use symmetry to obtain 53 systems\\(Section~\ref{sec:systems})};
\node[stage,draw=clay,fill=clay!5] (e) at (7.25,-1.34) {Prove generation and check the lifts\\(Sections~\ref{sec:systems} and~\ref{sec:exact})};
\node[stage] (f) at (7.25,0) {Apply descent and restriction to recover\\the six families at every length (Sections~\ref{sec:descent}--\ref{sec:short})};
\foreach \x/\y in {a/b,b/c,d/e,e/f}{\draw[go] (\x)--(\y);}
\draw[go] (c.east)--(d.west);
\end{tikzpicture}
\caption{The converse proof. Read down the left column and up the right. We pad checks shorter than 37 positions before the reduction and restrict back to their original positions at the end.}
\label{fig:roadmap}
\end{figure}

\renewcommand{\F}{\mathbb F_7}

Rosnes and Helmling \cite[Section~VI-D, Propositions~7--9]{RosnesHelmling_ALP_PrimeFields} established facetness for families I--IV, V and VI, respectively. We give a lifting proof of this direction and prove the converse they proposed in Conjecture~3. We retain their upper-bound convention. Each shift $k_i$ relabels the symbols after multiplication by $uh_i$.

Choose a family in Table~\ref{tab:families}. Assign the exceptional rows to distinct positions in the indicated order and use the ordinary row everywhere else. Write $\psi_i$ for the assigned rows. The ordinary row attains its maximum $M$ at $a$.

\begin{theorem}[Conjecture 3 of Rosnes and Helmling]\label{thm:main}
Let $n\ge3$ and $h\in(\F^*)^n$. The affine hull of $P(h)$ is given by the position sums, and $\dim P(h)=6n$. The facets, relative to this affine hull, are $f_{g,i}\ge0$ and the following inequalities, identifying duplicates. For each row assignment in Table~\ref{tab:families}, choose $u\in\F^*$ and $k\in\F^n$ with $\sum_{i=1}^n k_i=(n-1)a$. Include
\begin{equation}\label{eq:upper}
 \boxed{\displaystyle\sum_{i=1}^n\sum_{g\in\F}\psi_i(u h_i g+k_i)f_{g,i}\le(n-1)M.}
\end{equation}
\end{theorem}

\begin{table}[!ht]
\centering
\caption{The six families of Rosnes and Helmling \cite[Section~VI-D]{RosnesHelmling_ALP_PrimeFields} in the upper-bound convention of \eqref{eq:upper}.}
\label{tab:families}
\small\begin{tabular}{@{}cllrr@{}}
\toprule
 & Ordinary $\psi$ & Exceptional rows, in order & $a$ & $M$\\\midrule
I & $(0,1,2,3,4,5,6)$ & & 6&6\\
II & $(0,8,2,10,4,5,6)$ &&3&10\\
III & $(0,8,2,3,4,5,6)$ &&1&8\\
IV & $(0,8,9,3,4,12,6)$ &&5&12\\
V & $(0,1,9,3,4,5,6)$ & $(0,8,9,3,4,5,6)$ &2&9\\
VI & $(0,-1,-1,-1,-1,-1,-1)$ & $(0,0,0,-1,0,-1,-1)$ &0&0\\
   && $(0,1,1,0,1,0,0)$ &&\\
\bottomrule\end{tabular}
\end{table}

Subtracting $\psi_i(k_i)$ in row $i$ and $\sum_{i=1}^n\psi_i(k_i)$ on the right gives the shifted building blocks of \cite{RosnesHelmling_ALP_PrimeFields}. We prove in Corollary~\ref{cor:count} that the number of distinct facets is
\[
       7n+\bigl(24+6n+2n(n-1)\bigr)7^{n-1}.
\]
Here $n-1$ shifts are free. The last shift is determined by the sum. One exceptional row has $n$ possible positions, and an ordered pair has $n(n-1)$.

Lemma~\ref{lem:affine-coordinate} supplies the affine hull and coordinate facets.
\subsection{The role of exceptional positions}

Write $\psi$ for the ordinary row and $\psi_i$ for the row at position $i$. Subtract each value from its row maximum to obtain a nonnegative loss. The three scales we need are
\[
 \underbrace{M=\max_g\psi(g)}_{\text{ordinary maximum}},\qquad
 \underbrace{m_i=\max_g\psi_i(g)}_{\text{position maximum}},\qquad
 \underbrace{W=\sum_i m_i-(n-1)M}_{\text{loss on a tight word}}.
\]
Put $\ell_i(z)=m_i-\psi_i(z)$. In I--V we have $W=M$. In VI the ordinary maximum is zero, but the second exceptional row has maximum one, so $W=1$. Each loss has minimum zero and maximum $W$.

For a word $c$, write $z_i=u h_i c_i+k_i$. In I--V put $z_i=a-at_i$. In VI put $z_i=\beta_i-t_i$, where $\beta_i=1$ on the second exceptional row and zero elsewhere. In either case the check becomes $\sum_{i=1}^n t_i=1$ and \eqref{eq:upper} becomes
\[
                 \sum_{i=1}^n A_i(t_i)\ge1,\qquad A_i(t_i)=\ell_i(z_i)/W.
\]

Figure~\ref{fig:functions} plots the normalized costs. A word of sum one is tight precisely when the heights at its symbols sum to one.

A pair of entries equal to four illustrates why separate row tests are needed.
Take $n=3$ in family V and put the exceptional row first. The normalized costs are
\[
 A_i(g)=\frac{9-\psi_i(2-2g)}9,\qquad
 A_1(4)=\frac19,\qquad A_2(4)=A_3(4)=\frac89 .
\]
Indeed $2-2\cdot4=1$ in $\F$. Since $4+4=1$, both $(4,4,0)$ and $(4,0,4)$ are tight. The word $(0,4,4)$ costs $16/9$. Using the position with cost $1/9$ twice would give $2/9$, but each position can supply only one symbol. This is precisely why a test on a single row can fail to capture validity.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.272in,y=.75in,font=\footnotesize,text=ink]
\newcommand{\panel}[2]{%
  \node[font=\small] at (3.5,1.25) {#1};
  \foreach \x in {0,...,7} \draw[grid] (\x,0)--(\x,1);
  \foreach \y in {0,.5,1}\draw[grid] (0,\y)--(7,\y);
  \draw[ink!60] (0,1)--(0,0)--(7,0);
  \foreach \y in {0,1} \node[left,inner sep=2pt] at (0,\y) {$\y$};
  \foreach \g [count=\i from 0] in {0,1,2,3,4,5,6,0}
    \node at (\i,-.17) {$\g$};
  \node at (3.5,-.43) {#2};}
\newcommand{\curve}[4]{%
  \foreach \v [count=\i from 0] in {#4}
    \coordinate (p\i) at (\i,{\v/#1});
  \draw[#2,#3,line width=1.3pt,line join=round] (p0)--(p1)--(p2)--(p3)--(p4)--(p5)--(p6)--(p7);
  \foreach \i in {0,...,7} \filldraw[fill=#2,draw=white,line width=.35pt] (p\i) circle (1.9pt);}
\begin{scope}
  \panel{I\quad $W=6$}{$(0,6,5,4,3,2,1)/6$}
  \curve{6}{jade}{solid}{0,6,5,4,3,2,1,0}
\end{scope}
\begin{scope}[xshift=2.18in]
  \panel{II\quad $W=10$}{$(0,10,6,2,5,8,4)/10$}
  \curve{10}{jade}{solid}{0,10,6,2,5,8,4,0}
\end{scope}
\begin{scope}[xshift=4.36in]
  \panel{III\quad $W=8$}{$(0,8,2,3,4,5,6)/8$}
  \curve{8}{jade}{solid}{0,8,2,3,4,5,6,0}
\end{scope}
\begin{scope}[yshift=-1.64in]
  \panel{IV\quad $W=12$}{$(0,12,3,8,6,4,9)/12$}
  \curve{12}{jade}{solid}{0,12,3,8,6,4,9,0}
\end{scope}
\begin{scope}[xshift=2.18in,yshift=-1.64in]
  \panel{V\quad $W=9$}{\textcolor{jade}{$A(4)=8/9$}\enspace\textcolor{clay}{$A'(4)=1/9$}}
  \curve{9}{jade}{solid}{0,9,4,6,8,3,5,0}
  \draw[clay,dashed,line width=1.4pt] (3,{6/9})--(4,{1/9})--(5,{3/9});
  \fill[clay] (4,{1/9}) circle (2pt);
\end{scope}
\begin{scope}[xshift=4.36in,yshift=-1.64in]
  \panel{VI\quad $W=1$}{\textcolor{clay}{$Z'=\{3,5,6\}$}\enspace\textcolor{vio}{$Z''=\{4,6\}$}}
  \curve{1}{jade}{solid}{0,1,1,1,1,1,1,0}
  \draw[clay,dashed,line width=1.4pt] (2,1)--(3,0)--(4,1)--(5,0)--(6,0)--(7,0);
  \draw[vio,densely dotted,line width=1.7pt] (3,1)--(4,0)--(5,1)--(6,0);
  \foreach \i in {3,5,6} \fill[clay] (\i,0) circle (2.1pt);
  \foreach \i in {4,6} \draw[vio,line width=1pt] (\i,0) circle (3pt);
\end{scope}
\end{tikzpicture}
\caption{Normalized costs over $\F$. The last $0$ repeats the first symbol to show wraparound. Only the marked values matter. The solid line gives the ordinary row, used everywhere in I--IV. In V one position follows the dashed branch at $4$. In VI two distinct positions have extra zeros, one on $Z'$ (filled dots) and the other on $Z''$ (rings).}
\label{fig:functions}
\end{figure}

In VI put the $Z'$ and $Z''$ rows first, in that order. The word $(3,4,1)$ has sum one in $\F$ and costs $0+0+1=1$. Interchanging the first two symbols preserves the sum but raises the cost to $1+1+1=3$. These extra zeros distinguish VI from all five strictly positive families.

Each ordinary row satisfies $A(x+y)\le A(x)+A(y)$, as direct substitution on the 49 pairs verifies. All three exceptional rows fail this test. In V, $4+4=1$ but the two costs sum to $2/9$. In VI use $3+5=1$ on the first exceptional row and $4+4=1$ on the second. Both pairs are free. A word can use a given position only once, so these failures are compatible with validity.

\subsection{Lifting a three-position facet to every length}
We now switch from the nonnegative losses of Figure~\ref{fig:functions} to signed costs centered at a tight word. Place the exceptional rows first. Since there are at most two, the first three positions include an ordinary row. Subadditivity lets us merge the remaining positions into that row. A second property, the witness identity below, determines the coefficients when we reverse this operation.

We begin with the length-three base calculation.
Put the exceptional rows first. Take $u=1$, $h_i=1$ and canonical offsets $k^0=(0,a,\ldots,a)$. The all-zero word attains equality. Write $R_i(g)=\psi_i(k_i^0)-\psi_i(k_i^0+g)$ and denote the repeated row by $R_3$. At length three the inequality is $\sum_{i=1}^3 R_i(c_i)\ge0$. Here $R_3$ measures cost relative to a tight word at syndrome zero. Figure~\ref{fig:functions} uses syndrome one and a different labeling of the symbols.

\begin{lemma}\label{lem:base}
In each family the length-three inequality is a facet, $R_3$ is subadditive, and for each $g\in\F$ there is a triple $v$ with
\[
 \sum_{i=1}^3 v_i=-g,\qquad \sum_{i=1}^3 R_i(v_i)=-R_3(g).
\]
\end{lemma}
\begin{proof}
For $g\in\F$ form the $7\times7$ array
\[
        D_g(x,y)=R_1(x)+R_2(y)+R_3(-g-x-y).
\]
In each family, taking the minimum over the 49 entries for each $g$ gives the vector $-R_3$. In particular $D_0$ is nonnegative and a minimizing pair for $D_g$ gives the required triple. The same pairwise check gives $\min_{x,y}(R_3(x)+R_3(y)-R_3(x+y))=0$.

For each zero of $D_0$, form one row by concatenating the reduced indicators of $x,y,-x-y$. The indicator of zero is the zero vector and that of $j\ne0$ is the $j$th unit vector in $\R^6$. Table~\ref{tab:base} gives the results of row reduction. The zero word is tight, so rank 17 gives a face of dimension 17 in dimension 18. The positive maximum gives a strict word. Direct rational row reduction gives the displayed ranks. The formal proof in \path{lean7/F7Base.lean} solves the tight equations over $\R$ directly.
\end{proof}

\begin{table}[!ht]
\centering\small
\caption{The length-three tests. The rank uses the 18 nonzero-symbol indicators.}
\label{tab:base}
\begin{tabular}{@{}clrrr@{}}
\toprule
Family& $R_3$ on $0,\ldots,6$ & Tight triples & Rank & $\max D_0$\\\midrule
I & $(0,6,5,4,3,2,1)$ &28&17&7\\
II & $(0,6,5,4,10,2,8)$ &24&17&14\\
III & $(0,6,5,4,3,2,8)$ &24&17&14\\
IV & $(0,6,12,4,3,9,8)$ &22&17&21\\
V & $(0,6,5,4,3,9,8)$ &21&17&14\\
VI & $(0,1,1,1,1,1,1)$ &19&17&2\\
\bottomrule
\end{tabular}
\end{table}

For example, in VI the first two rows are $(0,0,0,1,0,1,1)$ and $(0,-1,-1,0,-1,0,0)$. For $g=1$ the triple $(2,4,0)$ has sum $-1$ in $\F$ and cost $-1$. Appending a $1$ produces a tight word. The point of the last assertion of Lemma~\ref{lem:base} is that each symbol in a new position can be tested this way.

\begin{proposition}\label{prop:lift}
Every inequality in \eqref{eq:upper} defines a facet.
\end{proposition}
\begin{proof}

For $n>3$ combine positions $3,\ldots,n$ into the single symbol $c_3+\cdots+c_n$. The resulting triple still sums to zero. Subadditivity gives
\[
 R_1(c_1)+R_2(c_2)+\sum_{j=3}^n R_3(c_j)
 \ \ge\ R_1(c_1)+R_2(c_2)+R_3\Bigl(\sum_{j=3}^n c_j\Bigr)\ \ge\ 0.
\]
Padding a strict triple by zeros gives a strict word.

Let $D$ be a centered equation on the tight words. Its right-hand side is zero. Restricting to the first three positions gives $D_i=rR_i$ there. For any $j>3$ put $g$ at position $j$, use the triple from Lemma~\ref{lem:base} and set the remaining symbols to zero. This word is tight, so $D_j(g)=rR_3(g)$. The same multiplier therefore works everywhere. To pass to arbitrary offsets and check coefficients apply $c_i\mapsto u h_i c_i+k_i-k_i^0$. This is a bijection to the all-ones code because the offset differences sum to zero.
\end{proof}

\section{A finite local test for the converse}\label{sec:profile}
It remains to exclude unlisted facets. We do this by expressing each valid centered inequality as a nonnegative combination of listed inequalities. If the sum defines a facet, every summand with positive weight must be tight on that facet. Section~\ref{sec:short} explains why this recovers the facet itself.

We work with the all-ones check. Translating a tight word to zero and subtracting the value at zero in each row gives $\sum_{i=1}^n A_i(c_i)\ge0$ with $A_i(0)=0$. Write $K_n$ for the cone of these valid arrays and $A(w)=\sum_{i=1}^n A_i(w_i)$. Coefficients may have either sign. To say that a list generates the cone means that every array in the cone is a nonnegative linear combination of listed arrays. A ray is the set of nonnegative scalar multiples of a nonzero vector, and a primitive integer representative is an integer vector on that ray whose entries have greatest common divisor one.

\begin{definition}[Minimal zero-sum word]
A word $w\in\mathbb F_7^n$ is a \emph{minimal zero-sum word} if $\sum_{i=1}^n w_i=0$, its support $\supp(w)=\{i:w_i\ne0\}$ is nonempty, and no proper nonempty subset of its support has sum zero.
\end{definition}

\begin{lemma}\label{lem:minimal-zero-sum}
It suffices to test minimal zero-sum words, and every minimal zero-sum word has at most seven nonzero positions.
\end{lemma}
\begin{proof}
Removing minimal zero-sum subsets splits any zero-sum word into disjoint minimal zero-sum words. Six nonzero symbols have all subset sums. Starting from $\{0\}$, adding a new symbol $g$ replaces the current set $S$ by $S\cup(S+g)$, strictly increasing its size until it fills $\F$, since $g$ generates the group. Given eight nonzero positions, reserve two and use a subset of the other six to cancel the first. This gives a nonempty zero-sum block omitting the second.
\end{proof}

Proposition~\ref{prop:prime-tight} bounds a single normalized tight word by six positions. To control all valid arrays in the present coordinates, we instead use the minimal zero-sum word bound above.

\paragraph{Why 10, 36 and 43 differ.}
The bound $10$ in Theorem~\ref{thm:harmonic} concerns normalized arrays with coverage. Here the arrays may have negative entries and we assume only validity. A minimal zero-sum word has at most six additional occupied positions besides a chosen symbol. For each of six nonzero symbols we retain six positions of least cost, at most $36$ in total. We test the remaining positions using seven copies of one common row, enough for a whole minimal zero-sum word. Thus a test may use a word of length $43$ although only $37$ rows have independent costs.

A \emph{profile} is a finite coefficient array consisting here of 36 separate symbol-cost rows and one background row, each a real-valued function on $\mathbb F_7$ that vanishes at zero. The cone $\HH$ consists of profiles valid on the 43-position check using seven copies of the background. There are $37\cdot6=222$ variables. For $n\ge37$, an expansion assigns the 36 separate rows to distinct positions and uses the background everywhere else. Every expansion is valid by Lemma~\ref{lem:minimal-zero-sum}, since a minimal zero-sum word can be represented using at most seven copies of the background row.

We say that a coefficient array $A$ dominates an array $X$ entrywise if every coefficient of $A$ is at least the corresponding coefficient of $X$.

\begin{proposition}\label{prop:retain}
If $n\ge37$, every $A\in K_n$ dominates an expansion from $\HH$ entrywise.
\end{proposition}
\begin{proof}
For each nonzero $g$ retain the six positions of least cost for $A_i(g)$, breaking ties arbitrarily. Enlarge their union to a set $S$ of exactly 36 positions. Use the retained rows unchanged and set $A_*(g)=\min_{i\notin S}A_i(g)$. This gives domination. To test a minimal zero-sum word on the 43 positions, assign its occupied separate rows first. Each use of $A_*(g)$ has seven possible physical positions of cost at most $A_*(g)$, namely the six positions of least cost and one outside minimizer. At most six positions are already occupied when a choice is made. Figure~\ref{fig:assign} illustrates the choice. Thus the minimal zero-sum word can be realized without increasing cost on the original check. Its cost is nonnegative.
\end{proof}

\begin{figure}[!hb]
\centering
\begin{tikzpicture}[x=.64cm,y=.58cm,font=\small,text=ink]
\node[anchor=east] at (0,2.15) {Cost for $g$};
\node[anchor=east] at (0,1.20) {First choice};
\node[anchor=east] at (0,.25) {Last choice};
\foreach \x/\v in {1/-2,2/-1,3/0,4/1,5/1,6/3,8/4}{
 \node at (\x,2.15) {$\v$};
 \foreach \y in {.25,1.20}
   \draw[rounded corners=1.5pt,draw=jade,fill=jade!7] (\x-.39,\y-.35) rectangle (\x+.39,\y+.35);
}
\foreach \x in {1,3,4,6} \node[ink] at (\x,1.20) {$\times$};
\foreach \x in {1,...,6} \node[ink] at (\x,.25) {$\times$};
\node[fill=jade,circle,inner sep=1.5pt,text=white] at (2,1.20) {$g$};
\node[fill=jade,circle,inner sep=1.5pt,text=white] at (8,.25) {$g$};
\draw[gray,densely dashed] (7,-.2)--(7,2.7);
\draw[ink!60] (.6,2.7)--(.6,2.9)--(6.4,2.9)--(6.4,2.7);
\node at (3.5,3.25) {Six retained choices};
\node[anchor=west] at (8.6,2.15) {$A_*(g)$};
\node[anchor=west] at (8.6,1.2) {four occupied};
\node[anchor=west] at (8.6,.25) {six occupied};
\end{tikzpicture}
\caption{Choosing a position for $g$. Crosses mark occupied positions. If all six retained positions are taken, the outside minimizer at cost $A_*(g)$ is unoccupied and can be assigned the required symbol.}
\label{fig:assign}
\end{figure}

\section{Completeness of the local facet list}\label{sec:descent}
We now work with 36 separate rows and one background row. Write $\HH$ for the cone of valid profiles from Section~\ref{sec:profile}. Our goal is to express every $A\in\HH$ as a nonnegative combination of candidates.

Suppose we subtract a small positive multiple of a candidate $X$ from $A$. On a word tight at $A$, any positive cost at $X$ immediately violates validity. On a strict word, the slack absorbs a sufficiently small subtraction. There are finitely many words. Thus we need a candidate that vanishes on every word tight at $A$. Lemma~\ref{lem:local} tests directions at the known candidates. Theorem~\ref{thm:descent} uses these tests to find the candidate needed for the unknown profile $A$.

Let $\TT$ consist of the 222 coordinate unit vectors and the following centered profiles. Choose $u\in\F^*$ and a row assignment from Table~\ref{tab:families} on the 36 separate positions. Require
\[
 \sum_{i=1}^{36} k_i=35a,\qquad \sum_{i=1}^{36}\psi_i(k_i)=35M.
\]
Set $X_i(g)=\psi_i(k_i)-\psi_i(ug+k_i)$ and $X_*(g)=M-\psi(ug+a)$ at the background. The two equations ensure both compatibility and tightness at zero. Every expansion of such a profile is in the list of Theorem~\ref{thm:main}, since each extra ordinary row adds $a$ and $M$ to the two sums. Hence $\TT\subset\HH$ by Proposition~\ref{prop:lift} and coordinate nonnegativity. An expanded background coordinate is a sum of coordinate inequalities.

For $X\in\HH$, let $T_{\HH}(X)$ consist of centered perturbations $D$ having nonnegative cost on every minimal zero-sum word tight at $X$. Tight words split into tight minimal zero-sum words by validity. Consequently $T_{\HH}(X)$ is the tangent cone of $\HH$ at $X$. Indeed $X+\epsilon D$ satisfies all previously tight tests for $\epsilon>0$, and the finitely many strict tests remain positive for sufficiently small $\epsilon$. Write $\mathcal V=\cone(\TT)$.

\begin{lemma}[Local inclusion, computer-assisted]\label{lem:local}
For every $X\in\TT$ with a negative entry,
\begin{equation}\label{eq:local}
                   T_{\HH}(X)\subseteq\mathcal V+\R X . \tag{L}
\end{equation}
\end{lemma}

The term $\R X$ allows arbitrary rescaling. Sections~\ref{sec:systems} and~\ref{sec:exact} prove \eqref{eq:local}. We first explain how it yields completeness.

\begin{theorem}[Descent on tight words]\label{thm:descent}
Lemma~\ref{lem:local} implies $\HH=\mathcal V$.
\end{theorem}
\begin{proof}
\emph{Step 1. Encode the tight words of $A$.}
Fix $A\in\HH$. If $A\ge0$ entrywise, coordinate rays suffice. Otherwise fix a negative entry. It lies in a separate row, since seven copies of any background symbol form a zero-sum word. Let $\mathcal W_A$ be the set of 43-position zero-sum words tight at $A$. For a profile $Y$, define
\[
 L(Y)=\sum_{w\in\mathcal W_A}Y(w).
\]
Each summand is nonnegative for $Y\in\HH$. Thus $L(A)=0$, and $L(Y)=0$ for a valid $Y$ precisely when every word in $\mathcal W_A$ is tight at $Y$.

\emph{Step 2. Find a candidate on the same face.}
Let $m$ be the negative of the chosen coordinate functional, so $m(A)>0$. Among $X\in\TT$ with $m(X)>0$, choose one minimizing $\alpha=L(X)/m(X)$. Such candidates exist. In family I take offset zero at the chosen row and six elsewhere. All six nonzero symbols have negative cost in that row.

The functional $L-\alpha m$ vanishes at $X$. It is nonnegative on every generator by minimality when $m>0$ and by $L\ge0$, $\alpha\ge0$ otherwise. Hence it is nonnegative on $\mathcal V+\R X$. Since $A$ is valid on every minimal zero-sum word, $A\in T_{\HH}(X)$. Lemma~\ref{lem:local} now gives
\[
             0\le (L-\alpha m)(A)=-\alpha m(A).
\]
Thus $\alpha=0$. Since $L(X)=0$ is a sum of nonnegative costs, every tight word of $A$ is tight at $X$.

\emph{Step 3. Increase the set of tight words.}
Subtract the largest multiple $\tau X$ preserving validity. Explicitly, take the minimum of the cost ratios $A(w)/X(w)$ over zero-sum words with $X(w)>0$, where $A(w)$ denotes the expanded cost. The set is nonempty by the affine-hull argument, since $X$ is centered and nonzero. The minimum is positive. Every old tight word remains tight and at least one more becomes tight. Induction on the number of strict words proves $A\in\mathcal V$.
\end{proof}

\begin{corollary}\label{cor:long}
For $n\ge37$, $K_n$ is generated by the coordinate rays and the centered inequalities of \eqref{eq:upper} tight at zero.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:retain} and expand the decomposition from Theorem~\ref{thm:descent}. The nonnegative difference is a combination of coordinate rays.
\end{proof}

\section{Transferring the cone result to the check polytope}\label{sec:short}

Assume Lemma~\ref{lem:local} for now. Corollary~\ref{cor:long} already gives generation for $n\ge37$. We can extend shorter arrays to that length and then set the added symbols to zero. Restricting a valid inequality always preserves validity. A special position is one carrying an exceptional coefficient row in the family from Table~\ref{tab:families}. The delicate issue is whether restricting such a position can produce a new facet.

\begin{lemma}[Survival of exceptional rows]\label{lem:survive}
Restrict an origin-tight inequality of \eqref{eq:upper} for the all-ones check by setting some positions to zero. If at least three positions remain and the restricted tight set has coverage, the restriction is again in the same family.
\end{lemma}
\begin{proof}
Let $S$ be the remaining positions. In the variables $z_i=u c_i+k_i$ the restricted tight words satisfy
\[
       \sum_{i\in S}\ell_i(z_i)=W-\sum_{i\notin S}\ell_i(k_i),
       \qquad \sum_{i\in S}z_i=\sum_{i\in S}k_i=:s .
\]
At position $i$, the loss at symbol $z_i$ is $\ell_i(z_i)=m_i-\psi_i(z_i)$, and $W$ is the total loss on an unrestricted tight word. Each remaining row has a symbol with loss $W$. Coverage puts that symbol in a restricted tight word. Since all losses are nonnegative, every removed row has zero loss at its fixed offset. We show that all exceptional rows remain.

\emph{Family V.} If its exceptional row were removed, all remaining rows would have loss values $9,8,0,6,5,4,3$. A tight word using symbol $1$ would need the other positions to contribute one. The smallest positive loss is three, contradicting coverage.

\emph{Family VI.} Suppose at most one exceptional row survives. Designate its position by $j$, taking an arbitrary position if none survives. Every other position has loss one off zero and zero at zero. Choose $i\ne j$. For each $g\ne0$ coverage supplies a tight word with $z_i=g$. This uses the entire budget of one. All positions outside $i,j$ must be zero and $z_j=s-g$ must be a maximizer. These are six different maximizers, whereas every row in VI has at most four.

Thus every removed position was ordinary and had offset $a$, its unique maximizer. Removing one such position reduces the offset sum by $a$ and the right-hand side by $M$, exactly as required.
\end{proof}

\begin{proof}[Deduction of Theorem~\ref{thm:main} from Lemma~\ref{lem:local}]

After translating a tight word to zero and scaling symbols by $h_i$, let $A\in K_n$ define a noncoordinate facet. If necessary, pad to length 37 using new rows of cost zero at zero and cost $\sum_{i,g}|A_i(g)|$ at every other symbol. The result is valid, since a single nonzero padded entry covers any possible deficit.

Use Corollary~\ref{cor:long} at length $\max(n,37)$ and restrict the decomposition to the original positions. For long checks this restriction is the identity. Every term is nonnegative on the code, so every term with positive coefficient vanishes on all tight words of the original facet. At least one such term is strict somewhere, since the facet is proper. Its face contains the facet and hence equals it. In particular the term has coverage and cannot be a coordinate inequality. Lemma~\ref{lem:survive} places it in the list. Undoing translation by a codeword preserves the required sum of offsets, and restoring the weights gives \eqref{eq:upper}. The converse was proved in Proposition~\ref{prop:lift}.
\end{proof}

\subsection{Eliminating repetitions}
\begin{corollary}[Facet count]\label{cor:count}
For $n\ge3$ and a full-support check, an irredundant full list of facet inequalities is obtained by using all units in families I--V and just $u\in\{1,3\}$ in family VI. The number of facets is
\[
       f_{6n-1}(P(h))=7n+\bigl(24+6n+2n(n-1)\bigr)7^{n-1}.
\]
\end{corollary}
\begin{proof}
Two upper bounds defining the same facet differ by positive scaling and addition of column-sum equations, by the affine-hull assertion of Theorem~\ref{thm:main}. Thus one may compare rows after subtracting each row minimum and dividing by its range whenever nonzero. A coordinate facet has just one nonconstant row. Its position and symbol determine it uniquely. In \eqref{eq:upper} every row is nonconstant.

The nine row types in Table~\ref{tab:families} have distinct multisets of normalized values. In I--V the seven values in each row are distinct. The smallest positive normalized values in I--IV and the two rows of V are $1/6,1/5,1/4,1/4,1/9,1/3$, respectively. Only III and IV agree, and their next values are $3/8$ and $1/3$. In VI there are only two values, and the three rows have respectively one, four and three maximizers. Hence equality of facets fixes the family and the position of each exceptional row. Within I--V, injectivity now recovers $u h_i g+k_i$ for every $g$, hence $u$ and every $k_i$.

For VI put $Q=\{1,2,4\}$, the subgroup of squares in $\F^*$. The sets of maximizers are $\{0\}$, $\{0\}\cup Q$ and $Q$. Comparing $(u,k)$ to $(u',k')$ acts on the argument at position $i$ by
\[
             z\longmapsto r z+s_i,\qquad r=u'/u,\qquad s_i=k_i'-r k_i .
\]
Each maximizer set has sum zero in $\F$ and cardinality prime to seven. Preservation of its sum forces $s_i=0$. Preservation of $Q$ then forces $r\in Q$. Conversely simultaneous multiplication of $u$ and $k$ by any $r\in Q$ preserves all three rows and the offset condition. The two cosets have representatives $1$ and $3$.

Each admissible choice of unit and row assignment leaves $7^{n-1}$ offset vectors. I--IV give $4\cdot6$ choices, V gives $6n$, and VI gives $2n(n-1)$ since its two exceptional positions are ordered. Adding the $7n$ coordinate facets proves the formula.
\end{proof}

For example, at length three there are $21+54\cdot49=2{,}667$ facets. Counting the $n$ independent column-sum equations as well gives the $8n$ term in \cite[Conjecture 3]{RosnesHelmling_ALP_PrimeFields}.

\subsection{The strictly positive case}
For $n\ge3$, let $Q_n^{(7)}$ consist of the arrays with $A_i(0)=0$, $A_i(1)=1$, $A_i(g)\ge0$ and $\sum_{i=1}^n A_i(t_i)\ge1$ whenever $\sum_{i=1}^n t_i=1$ in $\F$. Call an array strictly positive if $A_i(g)>0$ for every $i$ and every $g\ne0$.

\begin{corollary}[Strictly positive vertices over $\F$]\label{cor:positive-seven}
The strictly positive vertices of $Q_n^{(7)}$ are exactly the four common-row arrays I--IV in Figure~\ref{fig:functions} and the $n$ arrays obtained by choosing the exceptional position in V. Thus there are $n+4$.
\end{corollary}
\begin{proof}
At a strictly positive point, a two-sided perturbation $D$ must vanish at $0$ and $1$ in every row and satisfy $\sum_{i=1}^n D_i(t_i)=0$ on every tight word. These conditions suffice since all other inequalities have positive slack and there are finitely many.

Write any affine equation on the tight words as $\sum_{i=1}^n E_i(t_i)=d$, centering each row at zero. The singleton words give $E_i(1)=d$, so $E-dA$ is just such a perturbation. Conversely, any nonzero perturbation gives an independent equation on the tight words. The syndrome-one polytope has full dimension in centered coordinates by translation to the all-ones check and Lemma~\ref{lem:affine-coordinate}. The word $(1,1,6,0,\ldots,0)$ is strict. Hence vertexhood is equivalent to facetness of the word inequality.

A coordinate facet has constant rows outside one position, and VI has tied minima. Neither is possible here. In I--V every row of Table~\ref{tab:families} has a unique maximum at $a$. Thus the unique minimizing symbol $0$ in each normalized row must map to $a$. The transformed arguments are $a+u t_i$, so their sum is $na+u=(n-1)a$, forcing $u=-a$. The singleton cost fixes the scale, giving precisely Figure~\ref{fig:functions}. Conversely, Proposition~\ref{prop:lift} gives facetness for each listed array. The values at $4$ distinguish the $n$ choices in V.
\end{proof}

\section{Reduction to 53 systems}\label{sec:systems}
The only remaining obligation is the local inclusion \eqref{eq:local}. An allowed direction at a candidate satisfies the inequalities imposed by its tight words. To prove the inclusion we need only a system of necessary conditions on these directions, provided every solution of the resulting system lifts into $\mathcal V+\R X$.
We start with 222 entries. First, symmetries leave 53 candidates to consider. Second, we order rows that agree at the candidate, which lets us set aside nonnegative excesses. Third, we eliminate individual variables and record how to recover them. The final systems use the remaining, or \emph{reduced}, coordinates.

\subsection{Representatives and tight patterns}
Permutations of the 36 separate rows and simultaneous multiplication of all symbols by a unit preserve zero sums, $\TT$ and the relation of being tight. They therefore preserve \eqref{eq:local}. Row permutations fix the background position. Symbol scaling relabels the background along with every separate row.

An \emph{orbit} consists of all profiles obtained from one profile by these permutations and scalings. We need only one representative per orbit.
For each family assign its exceptional rows to the first slots, in table order. If there are $e$ such rows, enumerate their $7^e$ offsets. For the ordinary slots enumerate multiplicities $c_g\ge0$ of the offsets. Keep exactly the solutions of
\[
 \sum_g c_g=36-e,\quad
 \sum_g c_g g+\sum_{i=1}^e k_i=35a\ \text{in }\F,\quad
 \sum_g c_g\psi(g)+\sum_{i=1}^e\psi_i(k_i)=35M.
\]
Nonnegative deficits $M-\psi(g)$ bound the recursion for all ordinary symbols other than $a$. At $a$ the remaining multiplicity is determined. This accounts for every offset assignment up to permutation of the ordinary slots. For each unit form the centered rows from Section~\ref{sec:descent}. Sort the first 36 rows lexicographically and append the background. Taking the least result over the six units gives a canonical key. The keys agree precisely for profiles related by these symmetries, since sorting identifies exactly the permutations of the separate slots.

\begin{table}[!ht]
\centering\small
\caption{Offset choices up to permutations of ordinary positions, then orbits of profiles under all row permutations and common symbol scaling.}
\label{tab:orbits}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
 Family & I & II & III & IV & V & VI & Total\\\midrule
 Offset choices &11&8&7&7&13&19&65\\
 Noncoordinate orbits &11&8&7&7&13&7&53\\
\bottomrule
\end{tabular}
\end{table}

Total loss $W>0$ forces a negative entry in each noncoordinate candidate. Number the 53 keys in Table~\ref{tab:orbits} lexicographically from zero. The separate and background coordinate orbits have no negative entries, so neither requires the local inclusion test.

The minimal zero-sum supports provide the basic test patterns.
There are 47 nondecreasing lists of two to seven nonzero symbols of sum zero with no proper nonempty zero-sum sublist. Enumerate them by choosing occurrences, including repetitions. Call a separate slot \emph{distinguished} if its centered row differs from $X_*$. This depends on its offset and can include ordinary rows in Table~\ref{tab:families}.

Assign at most one occurrence of the list to each distinguished slot. The remaining multiplicities $m_g$ can use identical separate slots or the seven background copies. All these placements have the same cost at $X$. Keeping the assignments of cost zero gives all tight patterns. Their placements can have different costs at $D$.

\subsection{Choosing coordinates and ordering the perturbation}
\paragraph{Fix one coefficient.} Two perturbations that differ by a multiple of $X$ have the same values on tight words of $X$. This gives one free choice of origin.

Take the first negative coordinate $X_{i,g}$ in row order as the anchor. Replace $D$ by $D-(D_{i,g}/X_{i,g})X$. This sets the anchor to zero without changing any tight test or any comparison between entries of identical rows. The removed multiple is allowed in \eqref{eq:local}.

\paragraph{Order the interchangeable rows.}
We first treat the 52 systems other than system~9. For an order $\prec$ of the six nonzero symbols define group sizes as follows. For the multiplicities left after the distinguished slots are assigned, let
\[
 \rho_g=\max_{m:\,m_g>0}\ \sum_{h:\,g\preceq h}m_h ,
\]
taking zero for an empty maximum. We choose an order minimizing $\sum_g \rho_g$ over the $6!$ possibilities, breaking ties lexicographically. The ordering only affects the size of the calculation. Process the symbols in that order. Among the unselected separate slots identical to the background at $X$, take the $\rho_g$ smallest values of $D_{i,g}$, or all remaining slots if fewer are available. Sort this group by increasing $D_{i,g}$. Put it immediately after the earlier groups. This permutation fixes $X$. Thus any perturbation can be brought to this chamber, with arbitrary tie breaking.

For each tight pattern retain its assigned distinguished slots. Of the remaining occurrences, keep placements where each symbol $g$ uses only a slot in the prefix ending with its group or a background copy. Require distinct separate slots. Add comparisons within each group and from its last element to later retained slots for that symbol. These are necessary inequalities for the chosen chamber. Every perturbation under consideration satisfies these inequalities. We may drop the other minimal zero-sum word tests because proving \eqref{eq:local} for a larger set of perturbations proves it for the original set.

In all 52 cases the recorded group sizes have the following property. If any slot remains unselected, every symbol has a nonempty group. Each unselected entry is at least the last value of its own group. Replace it by that value, recording the excess as a nonnegative coordinate ray. No retained minimal zero-sum word test changes. We have reduced the problem to lifting the retained coordinates, with the forgotten rows filled by these last values.

\paragraph{The scalar case (system 9).}
For the profile from family I with offsets $(0,6,\ldots,6)$ and $u=-1$, the first separate row is $(-6,-5,\ldots,-1)$ and all others, including the background, are $(1,2,\ldots,6)$. A tight minimal zero-sum word uses a symbol $t\ne0$ at the negative position. Its other symbols sum as integers to $7-t$. Conversely such a placement has total integer symbol sum seven, so no proper nonempty subword can sum to zero modulo seven. For $g=1,\ldots,5$ group sizes $\lfloor6/g\rfloor$ suffice. Indeed the symbols still to be assigned at stage $g$ are at least $g$ and have total weight at most six.

In a tight minimal zero-sum word, a six in an ordinary slot or a background copy occurs only with a one at the negative position. Fix the perturbation at that negative coordinate to zero. The 36 remaining symbol-six variables are individually nonnegative and can be split off. As Figure~\ref{fig:groups} shows, there are 13 selected ordinary slots and 22 unselected ones. Thus $36+5\cdot22=146$ nonnegative variables and the one fixed coordinate leave $222-146-1=75$ coordinates in the coupled system.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.58cm,y=.72cm,font=\small,text=ink]
\foreach \i in {0,...,12}{
  \pgfmathtruncatemacro{\idx}{\i+1}
  \ifnum\i<6 \def\shade{jade}\else\ifnum\i<9 \def\shade{vio}\else\def\shade{clay}\fi\fi
  \draw[rounded corners=1.3pt,draw=\shade,fill=\shade!8] (\i,0) rectangle +(0.89,.76);
  \node at (\i+.445,.38) {\idx};
}
\node[jade] at (2.9,1.2) {$g=1$};
\node[vio] at (7.4,1.2) {$g=2$};
\node[clay] at (9.9,1.2) {$3$};
\node[clay] at (11.44,1.2) {$4$};
\node[clay] at (12.44,1.2) {$5$};
\draw[ink!55] (0,-.12)--(0,-.36)--(8.9,-.36)--(8.9,-.12);
\node at (4.45,-.78) {Allowed prefix for symbol $2$};
\draw[rounded corners=1.4pt,fill=grid!40,draw=ink!40] (13.65,0) rectangle (17.1,.76);
\node at (15.375,.38) {22 others};
\end{tikzpicture}
\caption{Groups in the scalar neighborhood. The negative row and the background lie outside this diagram. Only the current symbol determines the ordering within a group.}
\label{fig:groups}
\end{figure}
\paragraph{Triangular substitution.}
Suppose a remaining variable $y$ occurs in exactly one inequality, with coefficient one, say $y+\ell(z)\ge0$. Replace $y$ by $s-\ell(z)$ with $s\ge0$. This is invertible, and $s$ is now independent of the remaining inequalities. At each step take the first eligible variable in row order, with symbols in increasing order within a row, and continue until none is eligible. Undoing the substitutions in reverse order gives a linear map from the final coupled variables and the split variables back to the original coordinates. In all 1,524 pivots every other positive coefficient belongs to the retained variables or to the anchor. For a unit slack these are zero. Reverse substitution therefore adds only nonnegative multiples of already reconstructed entries to a nonnegative slack. Every split direction lifts to a nonnegative vector. The excess above a group threshold already gives a coordinate ray.

Appendix~\ref{app:worked} illustrates two linked substitutions in system 36.

\subsection{Generation and lifting}
We need to prove both that a proposed list suffices in the reduced coordinates and that every listed vector gives an allowed direction back in the original coordinates. The second task has short certificates, even when the first requires a large enumeration.

Write $R_jy\ge0$ for the homogeneous system left in $d_j$ variables after these operations, and $X$ for representative $j$. Let $T_j$ undo the substitutions with zero independent slacks and copy the threshold values into the unselected positions. The map $T_j$ is linear. The construction proves that, after ordering identical rows, every $D\in T_{\HH}(X)$ has the form
\begin{equation}\label{eq:lift}
       D=\lambda X+T_j y+q,\qquad R_jy\ge0,\quad q\ge0,\quad\lambda\in\R .
\end{equation}
Here $\lambda X$ restores the anchor and $q$ contains the nonnegative contributions of the split variables and the discarded excesses.

For each system the certificate supplies a finite list $\mathcal U_j$ of integer directions. For every $v\in\mathcal U_j$, put $z=T_jv$. The membership certificate consists of integers $d>0$, $\gamma$ of either sign, $a_\nu\ge0$ and profiles $X^\nu\in\TT$ satisfying
\begin{equation}\label{eq:membership}
                  d z+\gamma X\ \ge\ \sum_\nu a_\nu X^\nu
                  \qquad\text{componentwise}.
\end{equation}
Each $X^\nu$ is specified by an orbit index, a common multiplier and a sequence of transpositions. The difference in \eqref{eq:membership} is a nonnegative combination of coordinate rays. Division by $d$ proves $T_jv\in\mathcal V+\R X$. Lean verifies these comparisons for all 6,159 directions and the nonnegativity checks for all 1,524 triangular pivots.

It remains to establish generation. A list can pass every membership test and still miss a direction. We must therefore prove the inclusion
\begin{equation}\label{eq:generate}
       \{y\in\R^{d_j}: R_jy\ge0\}\ \subseteq\ \cone(\mathcal U_j). \tag{G}
\end{equation}
Only this direction of inclusion is needed. Once it holds, linearity in \eqref{eq:lift} and the membership certificates give the local inclusion.

\section{Exact certification of cone generation}\label{sec:exact}
We prove \eqref{eq:generate} by exact enumeration for 46 systems and by direct elimination for the seven systems of family VI.

\subsection{Exact double description}
Fix a system $Ry\ge0$ and omit the subscript $j$. We use the method of \cite{FP} with arbitrary-precision integers. To make a nonzero integer ray primitive, divide by the positive gcd of its entries.

\paragraph{Algorithm 1. Checking the generators.}
The input consists of rows $r_1,\ldots,r_m$ in a proposed order, initial rays $v_1,\ldots,v_d$ and a proposed final list $U$.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item Check that the order is a permutation, that the initial rays are primitive and that the matrix $(r_i v_j)_{i,j\le d}$ is diagonal with positive diagonal entries.
\item For $k=d+1,\ldots,m$, keep every current ray $u$ with $r_k u\ge0$. For each pair of old rays $u,v$ with $r_k u>0>r_k v$, find their common tight rows. Skip the pair if a third old ray vanishes on all those rows. Otherwise add the primitive representative of
\[
 (r_k u)v-(r_k v)u.
\]
Update the tight sets and discard duplicates before taking the next cut.
\item Accept exactly when all checks pass and the final set of primitive rays equals $U$.
\end{enumerate}

The initial diagonal pairing is nonsingular, hence the initial cone is simplicial and its displayed generators are exact. The sum of the first $d$ rows defines a strictly positive functional $L$ on this cone off the origin. Intersect each successive cone with $Ly=1$. This is a bounded section because the initial section is a simplex. Its vertices correspond bijectively to the current extreme rays. For a pair of distinct vertices the common tight inequalities define the smallest face containing them. This face is an edge exactly when it has no third vertex. A vertex created by a cut must be on an old edge, because a single hyperplane reduces dimension by at most one in the relative interior of the smallest old face. Conversely a strictly crossing edge gives a new vertex. This proves the update. For a new ray the tight old rows are exactly the common rows, since its expression uses positive coefficients. The new row is also tight.

Appendix~\ref{app:worked} follows the first cut in system 36. Appendix~\ref{app:pairs} gives the certificate that allows the checker to skip a crossing pair.

\subsection{Direct elimination for family VI}\label{sec:elimination}
For systems 45--51 we adjust a signed representation along five to seven kernel directions until every coefficient is nonnegative.

Write $R$ for the matrix of a reduced system, and let $V$ have the proposed rays as columns after positive integer scaling. The certificate supplies an integer matrix $N$ and a list of integer vectors $h_1,\ldots,h_k$ satisfying
\[
                         VN=7I,\qquad Vh_i=0.
\]
For a feasible $x$ start with $c=Nx$. This gives $Vc=7x$, but some components of $c$ could be negative. We seek real numbers $t_i$ for which
\[
                         c+\sum_{i=1}^k t_i h_i\ge0.
\]
A solution expresses $x$ as a nonnegative combination of the proposed rays after division by seven.

Start with all coordinate tests $w=e_i$. Store a test as a list of indices, retaining repetitions, so its value is the sum of the indexed coefficients. At a step with direction $h$ compute $\sigma_w=w^\mathsf{T}h$. The certificate verifies $\sigma_w\in\{-1,0,1\}$ for every current test and the existence of a positive slope. Retain all zero-slope tests. For every positive-slope test $u$ and negative-slope test $v$, insert $u+v$ by concatenating their lists.

To see why this suffices, suppose $y$ passes the new tests. To satisfy an old positive test at $y+t h$ one needs $t\ge-u^\mathsf{T}y$. Choose the largest such lower bound. For every negative test $v$, all pair tests imply $-u^\mathsf{T}y\le v^\mathsf{T}y$, so the chosen $t$ satisfies its upper bound. The zero-slope tests are unchanged. Reversing the steps therefore yields all required adjustments.

For each surviving test $w$ the certificate gives a list of row indices $J_w$ and Lean verifies the integer identity
\[
                    w^\mathsf{T}N=\sum_{r\in J_w}R_{r,\cdot}.
\]
Consequently $Nx$ passes every final test whenever $Rx\ge0$. The preceding argument gives the desired nonnegative representation. Table~\ref{tab:elimination} gives the size of each calculation.

We use numerical linear algebra to suggest $N$ and the kernel directions. The exact identities suffice even if the directions are dependent.

\begin{proof}[Proof of Lemma~\ref{lem:local}]
Elimination gives \eqref{eq:generate} for systems 45--51. For 0--44 and 52, the verified enumeration certificates show that the proposed rays generate the reduced cone (Appendix~\ref{app:pairs}), proving \eqref{eq:generate} in these cases as well. Hence $y$ in \eqref{eq:lift} is a nonnegative combination of listed directions. By \eqref{eq:membership}, $T_jy\in\mathcal V+\R X$. The same holds for $D$ by \eqref{eq:lift}. Undoing the symmetries gives \eqref{eq:local} for every candidate with a negative entry.
\end{proof}

\section{Verification and reproducibility}\label{sec:verification}
Lean~4 with mathlib verifies the general bound and the three classifications for arbitrary $n\ge3$ and full-support checks. For seven symbols the formal proof combines 46 enumeration certificates with seven elimination proofs. The reported dependencies of the main results use only propositional extensionality, choice and quotient soundness. Appendix~\ref{app:details} gives the proof entry points, the enumeration checks and instructions for rebuilding from source.

As a separate check, we computed the exact hulls in reduced coordinates with \texttt{cddlib} using GMP arithmetic. The primitive inequalities, including constants, agreed with the formulas for $p=3$ at lengths three through five, $p=5$ at lengths three and four, and $p=7$ at length three. These finite checks do not establish the arbitrary-length statements.

The supplement contains compiler reports and exact checks. The full archive includes the seven-symbol Lean sources.

\section{Conclusion} This paper studies the facet structure of single-parity-check (SPC) polytopes over prime fields, the local polytopes used in linear-programming decoding of nonbinary LDPC codes. It establishes a general bound on exceptional coefficient positions and proves complete facet descriptions for field sizes 3, 5, and 7, clarifying which local constraints define the LP relaxation and providing a foundation for exact formulations of LP decoders. Natural open problems include extending the completeness classification to larger prime fields, determining whether the general bound on exceptional positions is sharp, and finding efficient ways to generate or separate the relevant inequalities as the field size grows. A further question is how these sharper local descriptions can make LP decoding more computationally practical or improve decoding performance for nonbinary LDPC codes.

\paragraph{Use of artificial intelligence.}
We used OpenAI ChatGPT and Codex extensively to develop proof strategies, including the minimum-cost witness argument, and to draft and revise proofs and exposition. These tools generated figures, computational scripts, Lean code and certificates. We also used AI to review arguments and compare them with formal statements. Such reviews do not constitute peer review. Lean checks the formal statements. Their correspondence to the manuscript, historical claims and computational timings require separate assessment.

\clearpage
\appendix
\section{Computational details and proof files}\label{app:details}
\subsection{A worked reduction and first cut}\label{app:worked}
System 36 contains two linked pivot variables.
Here three slots are distinguished and seven more are selected. With the background this leaves $11\cdot6=66$ coordinates $w_0,\ldots,w_{65}$ before anchoring. The anchor is $w_0$. Two successive pivots remove $w_{57}$ from $w_{57}-w_{45}\ge0$ and then $w_{45}$ from $w_6+w_{12}+w_{45}\ge0$. If $s,t$ are the corresponding slacks, reconstruction gives
\[
        w_{45}=t-w_6-w_{12},\qquad w_{57}=s+t-w_6-w_{12}.
\]
The slack $t$ contributes positively to both entries. The retained variables $w_6,w_{12}$ can contribute with either sign. In all, 30 pivots and one anchor leave 35 variables in this system.

The first cut in system 36 illustrates the exact enumeration.
After the 35 basis rows, the first cut is row 26 of 118, $y_3+y_4\ge0$ (indices start at zero). Of the 35 initial rays, three are positive on this row, two are negative and 30 are tight. Every pair of vertices of the initial simplex is adjacent. The first cut therefore retains 33 rays and creates six.

For instance, the projections of rays $u$ and $v$ with indices 2 and 1 onto $(y_3,y_4)$ are $(3,0)$ and $(0,-3)$. The new vector is $3v+3u$. Its entries have greatest common divisor nine, so the primitive ray projects to $(1,-1)$. Later sections need not be simplices. The adjacency test leaves 55 final rays after considering 1,876 crossing pairs in this system.

\subsection{Certifying rejected pairs}\label{app:pairs}
Rejected pairs admit short exact certificates.
Normalize the rays to the section $Ly=1$. Write $Z(x)$ for the set of processed rows tight at $x$. Suppose a cut separates two vertices $u$ and $v$, and put $U=Z(u)\cap Z(v)$. A certificate for skipping this pair is the index of a feasible point $w$ on the section with
\[
   U\subsetneq Z(w),\qquad Z(w)\ne Z(u),\qquad Z(w)\ne Z(v).
\]
Indeed, if $[u,v]$ were an edge, every feasible point tight on $U$ would lie on that edge. The two inequalities exclude its endpoints. Every relative interior point has tight set exactly $U$, a contradiction.

This argument lets us keep extra feasible points. Start with the vertices of the initial simplex. At each cut keep every feasible old point and insert the crossings for which no certificate is supplied. Every inserted point is feasible, and the edge argument shows that every new vertex is present. Thus the list continues to contain every vertex. We may also omit some input rows, since this only enlarges the section to be covered. At the end we check that each retained tight set matches that of a listed direction with positive $L$-value. For a vertex the tight rows and the normalization determine a unique point, so the listed directions suffice.

Several pair tests can be checked simultaneously.
Fix $u$ and a witness $w$ with $Z(w)\nsubseteq Z(u)$. For a negative endpoint $v$ we need only check
\[
   (Z(u)\setminus Z(w))\cap Z(v)=\varnothing
   \quad\text{and}\quad Z(v)\ne Z(w).
\]
The first condition gives containment of the common rows, and the choice of $w$ makes it strict. Store the tight sets as bit masks of width $\ell$. Pack the masks for consecutive $v$ in blocks of $\ell+1$ bits, reserving the high bit of each block. Both tests reduce to testing whether a mask $x$ vanishes. For $0\le x<2^\ell$, adding $2^\ell-1$ sets the high bit exactly when $x\ne0$, without a carry into the next block. One witness can therefore certify many rejections at once. The theorem \texttt{flags\_ok} in \texttt{Lanes.lean} proves that each marked pair satisfies the single-pair test. The checker accounts for every crossing by either a valid rejection or an explicit intersection.

\subsection{Proof dependencies and enumeration counts}
\begin{table}[!ht]
\centering\small
\caption{Sizes of the seven elimination certificates. Final tests include repetitions.}
\label{tab:elimination}
\begin{tabular}{@{}lrrrrrrr@{}}\toprule
System &45&46&47&48&49&50&51\\\midrule
Dimension &32&32&32&30&30&30&30\\
Proposed rays &39&39&39&36&35&35&36\\
Adjustments &7&7&7&6&5&5&6\\
Final tests &86&86&342&111&56&56&111\\\bottomrule
\end{tabular}
\end{table}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=ink,
  box/.style={draw=jade,fill=jade!5,align=center,inner sep=4pt,
    rounded corners=2pt,text width=4.15cm,minimum height=1.12cm},
  arr/.style={-Latex,semithick,draw=ink!75}]
\node[box] (lift) at (0,0) {Membership of the lifts\\6,159 directions, \eqref{eq:membership}};
\node[box] (seven) at (5.5,0) {Generation \eqref{eq:generate}\\7 elimination proofs};
\node[box,draw=clay,fill=clay!6] (other) at (11,0) {Generation \eqref{eq:generate}\\46 exact enumerations};
\node[box,text width=5.25cm] (gen) at (8.25,-1.85) {Every feasible reduced vector\\is generated by its list};
\node[box,text width=4.15cm] (proj) at (0,-1.85) {Reconstruction \eqref{eq:lift}\\and nonnegative excess};
\node[box,text width=5.75cm] (loc) at (4.15,-3.8) {Local inclusion \eqref{eq:local} for all candidates\\with a negative entry};
\node[box,text width=5.75cm] (all) at (4.15,-5.55) {Descent and restriction\\Completeness for every $n\ge3$};
\draw[arr] (seven.south) -- ([xshift=-1.55cm]gen.north);
\draw[arr] (other.south) -- ([xshift=1.55cm]gen.north);
\draw[arr] (proj.south) -- ([xshift=-2.3cm]loc.north);
\draw[arr] (gen.south) -- ([xshift=2.3cm]loc.north);
\draw[arr] (lift.east) -- ++(.48,0) |- ([yshift=.37cm]loc.north) -- (loc.north);
\draw[arr] (loc.south) -- (all.north);
\end{tikzpicture}
\caption{How the two parts of the completeness proof meet. The shaded enumeration box uses the rejected-pair test. The original enumeration also covered the seven elimination cases.}
\label{fig:verification}
\end{figure}

Theorems \texttt{row\_evaluation} and \texttt{ray\_identity} identify the integer data with the real forms and directions used in the proof. Table~\ref{tab:execution} records the workload of the original arbitrary-precision enumeration, including the seven systems subsequently proved by elimination. The counts describe this computation only. The Lean proof checks the certificates against its own definitions.

\begin{table}[!ht]
\centering\small
\caption{Original enumeration workload. The first three rows partition the 46 systems handled by enumeration. A crossing pair is counted before testing adjacency.}
\label{tab:execution}
\begin{tabular}{@{}lrrrr@{}}\toprule
Systems & Dimension & Rows & Directions & Crossing pairs\\\midrule
9 (scalar) &75&4,556&347&227,266,639\\
18 &64&2,940&455&175,023,855\\
Other 44 &&21,701&5,098&27,241,516\\\midrule
All 46 &&29,197&5,900&429,532,010\\
45--51 (family VI) &&366&259&424\\\midrule
All 53 &&29,563&6,159&429,532,434\\\bottomrule
\end{tabular}
\end{table}

\subsection{Lean entry points and reproduction}
\begingroup
\renewcommand{\F}{\mathbb F}

In \path{lean35}, \path{Paper.lean} and \path{Results.lean} cover Proposition~\ref{prop:ternary} and Theorem~\ref{thm:formulation}, including the hulls, facets and counts. The file \path{Rosnes.lean} verifies the quinary correspondence. For Propositions~\ref{prop:prime-tight} and~\ref{prop:exchange} see \path{PrimeTight.lean}, \path{RowCosts.lean}, \path{Exchange.lean} and \path{FacetExchange.lean}.

\endgroup

\paragraph{General bound.}
The file \path{Harmonic.lean} proves the integer estimate in \texttt{exceptional\_divisor} and its harmonic consequence in \texttt{harmonic\_bound}.  The theorem \texttt{facet\_harmonic} in \path{HarmonicAudit.lean} applies both estimates to geometric facets after normalization.

\paragraph{Seven symbols.}
The theorem \texttt{F7.listed\_facet} proves facetness. Figure~\ref{fig:verification} shows how generation enters the converse.
Lean verifies all 53 systems. In \path{Final.lean}, the theorem \texttt{discharge} supplies the proofs for systems 9 and 18 to the earlier assembly in \path{Revision.lean}. Thus \texttt{all\_cores} has no remaining certificate hypothesis. The theorems \texttt{full\_list}, \texttt{full\_count} and \texttt{hull} give the bijection with facets, their number and the convex hull in full indicators. Theorems \texttt{positive} and \texttt{positive\_number} classify and count the strictly positive vertices. Only the standard Lean axioms of propositional extensionality, choice and quotient soundness occur in the dependency reports.

\paragraph{Reproduction.}
The full archive \path{Prime-Fields-Lean.zip} contains two projects with separate dependency manifests. Use \path{lean35} for the general bound and the three- and five-symbol results, and \path{lean7} for the seven-symbol results. The archive's \path{Claim-Map.md} links the statements to Lean declarations. On Linux, extract the archive into a fresh directory with elan, Git and Python~3.10 or later installed. From that directory run
\begin{verbatim}
sha256sum -c SHA256SUMS
(cd lean35 && lake exe cache get)
(cd lean7 && lake exe cache get)
python3 check.py lean35 HarmonicAudit
python3 check.py lean7 PaperAudit
\end{verbatim}
The optional scripts in \path{checks/} reproduce the small hulls, verify the finite reductions and membership certificates, and replay the exact enumeration for all 53 systems. The file \path{Systems.csv} lists the theorem for each checked system. The Lean proofs need no precomputed local proof objects or external enumeration program.


\begingroup\small
\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\setlength{\parskip}{0pt}
\bibitem{UsingLPToDecodeBLCs_FeldWainKarg}
J.~Feldman, M.~Wainwright, and D.~Karger, ``Using linear programming to decode
  binary linear codes,'' \emph{IEEE Transactions on Information Theory},
  vol.~51, no.~3, pp. 954--972, 2005.

\bibitem{5208570}
M.~F. Flanagan, V.~Skachek, E.~Byrne, and M.~Greferath, ``Linear-programming
  decoding of nonbinary linear codes,'' \emph{IEEE Transactions on Information
  Theory}, vol.~55, no.~9, pp. 4134--4154, 2009.

\bibitem{HMTF4}
R.~Hildebrand, G.~L. Matthews, and I.~Tarasenkov, ``Exact facets and
  pseudocodeword characterization over {$\mathbb F_4$}, with extensions to
  {$\mathbb F_{2^m}$},'' manuscript, in preparation.

\bibitem{RosnesHelmling_ALP_PrimeFields}
E.~Rosnes and M.~Helmling, ``Adaptive linear programming decoding of nonbinary
  linear codes over prime fields,'' \emph{IEEE Transactions on Information
  Theory}, vol.~66, no.~3, pp. 1281--1317, 2020, theorem and conjecture numbers
  refer to \href{https://arxiv.org/abs/1708.06959v2}{arXiv:1708.06959v2}.

\bibitem{FP} K. Fukuda and A. Prodon. Double description method revisited. In \emph{Combinatorics and Computer Science}, Lecture Notes in Computer Science 1120, Springer, 1996, pp.~91--111.

\bibitem{DaveyMacKayGFq}
M.~C. Davey and D.~J. C. MacKay, ``Low-density parity check codes over
  $\mathrm{GF}(q)$,'' \emph{IEEE Communications Letters},
  vol.~2, no.~6, pp.~165--167, 1998.

\bibitem{DeclercqFossorier}
D.~Declercq and M.~Fossorier, ``Decoding algorithms for nonbinary LDPC codes
  over $\mathrm{GF}(q)$,'' \emph{IEEE Transactions on Communications},
  vol.~55, no.~4, pp.~633--643, 2007.

\bibitem{HoEtAlRLNC}
T.~Ho, M.~M{\'e}dard, R.~Koetter, D.~R. Karger, M.~Effros, J.~Shi, and
  B.~Leong, ``A random linear network coding approach to multicast,''
  \emph{IEEE Transactions on Information Theory}, vol.~52, no.~10,
  pp.~4413--4430, 2006.

\bibitem{JeroslowParityPolytope}
R.~G. Jeroslow, ``On defining sets of vertices of the hypercube by linear
  inequalities,'' \emph{Discrete Mathematics}, vol.~11, no.~2, pp.~119--124,
  1975.

\bibitem{FeldmanThesis}
J.~Feldman, \emph{Decoding Error-Correcting Codes via Linear Programming}.
  Ph.D. dissertation, Massachusetts Institute of Technology, 2003.
\bibitem{DinuVodicka}
R.~Dinu and M.~Vodi\v{c}ka, \href{https://doi.org/10.1016/j.jalgebra.2021.02.012}{\textquotedblleft Gorenstein property for phylogenetic trivalent trees,\textquotedblright{}}
\emph{Journal of Algebra}, vol.~575, pp.~233--255, 2021.
The ternary description appears in Theorem~2.2 of \href{https://arxiv.org/abs/2003.04751}{arXiv:2003.04751}.
\end{thebibliography}
\endgroup
\end{document}